\documentclass[11pt,a4paper]{article}
\usepackage[left=23mm,right=23mm,top=25mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,graphicx}
\definecolor{ink}{HTML}{102D42}
\definecolor{sea}{HTML}{076964}
\usepackage[colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
 pdftitle={Heat transport in stress-free Rayleigh-Benard convection at infinite Prandtl number},pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\ov}{\overline}

\newcommand{\DD}{\mathcal D}
\newcommand{\CC}{\mathcal C}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\DJLW}{\href{https://arxiv.org/abs/2612.03184v2}{Ding, Jin, Li and Wen}}
\hypersetup{pdfauthor={Zhonghan Wang}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Heat transport in stress-free Rayleigh--B\'enard\\[4pt] convection at infinite Prandtl number\par}
\medskip
{\large Zhonghan Wang\par}
\end{center}
\begin{abstract}
We study heat transport between isothermal stress-free plates at infinite Prandtl number. For smooth steady two-dimensional solutions with zero mean horizontal velocity we prove $Nu=o(Ra^{2/5})$ uniformly in the horizontal period. A rescaled limit with positive wall flux would require accessible unbounded streamlines. We use these streamlines to select regions whose curvature energy must vanish, although they contain a positive density of cells with nonzero energy. For time-dependent solutions in two and three dimensions we prove $\limsup_{Ra\to\infty} Nu/Ra^{2/5}<0.1498786$ for the long-time Nusselt number, uniformly in the periods and initial data. This second argument uses heat profiles along trajectories on the plates and an estimate for the Stokes response.
\end{abstract}

\section*{Two questions at the same scale}
In a horizontally periodic layer of unit height, $Nu$ measures the ratio of vertical heat transport to conduction alone. The free-slip boundary condition leaves the tangential velocity on each plate unconstrained in magnitude. How much heat can the resulting wall motion transport as the Rayleigh number $Ra$ grows?

Whitehead and Doering obtained bounds with exponent $5/12$ for two-dimensional stress-free convection and for infinite-Prandtl convection in three dimensions \cite{wd1,wd2}. Ding, Jin, Li and Wen \cite{ding} obtained exponent $2/5$ in both settings, with the planar estimate uniform in the Prandtl number. Here we fix infinite Prandtl number and ask whether steady plane flows can saturate this scale, and how small a coefficient can be proved when the flow varies in time. Work on steady rolls \cite{rolls,high} motivates allowing the horizontal wavelength to vary with $Ra$. Our steady estimate covers arbitrary smooth solutions in its class, without a prescribed roll geometry.

Part I treats the first question by a contradiction argument on a half-plane. Horizontal stationarity there comes from random translation of a steady solution. Part II starts afresh with the evolution problem. It takes the long-time upper limit at fixed parameters before estimating the high-Rayleigh-number limit. The arguments give neither a fixed power saving in Part I nor a $3/8$ bound in general.

\clearpage
\section*{\color{sea}Part I. Steady plane flows}
\noindent\textbf{Steady theorem.} Let $\mathcal S(R)$ consist of the smooth, horizontally periodic, steady solutions in two dimensions specified below, with arbitrary period and zero mean horizontal velocity. Then
\[
\lim_{R\to\infty}\ \sup_{\mathcal S(R)}\frac{Nu}{R^{2/5}}=0.
\]
\section{A stationary limit from the plate}

Write $N=Nu$, $R=Ra$. In unit-height variables $-\Delta u+\nabla p=RTe_z$, $\nabla\cdot u=0$, $u\cdot\nabla T=\Delta T$, and $u=(U,w)$ with $w=U_z=0$ at both plates, $T=1$ below and $0$ above. The mean horizontal velocity is zero. We take smooth solutions. Horizontal integrals are normalized in mean quantities. The maximum principle gives $0\le T\le1$. The vertical heat current has horizontal mean $N$ at every height. Testing the equations by $u,T$ gives the total kinetic and thermal gradient energies $R(N-1)$ and $N$.

We first establish a coarse estimate that fixes the scale of the limit. All volume norms here use the normalized horizontal integral. Testing the Stokes equation by $-\Delta u$ gives $\|\Delta u\|_2\le R$. Indeed, $\Delta u$ is divergence free and has zero normal trace since $w_{xx}=0$ and $w_{zz}=-U_{xz}=0$ at the plates. Thus $\|w_{zz}\|_2\le R$ by the sine expansion. For each $x$, $w_z$ has zero vertical mean. Integrating the derivative of $w_z^2$ from a zero and applying Cauchy--Schwarz gives
\[
\sup_z\|w_z(\cdot,z)\|_{2,x}^2\le 2\|w_z\|_2\|w_{zz}\|_2\le 2(RN)^{1/2}R.
\]
For $N\ge2$, average the heat current over $0<z<d=2/N$. Since $0\le T\le1$ and $w$ vanishes on the bottom, $N\le1/d+C d R^{3/4}N^{1/4}$. It follows that $N=O(R^{3/7})$ as $R\to\infty$, independently of the period.

Suppose along a sequence $R\to\infty$ that $N\ge cR^{2/5}$. Use units of length $h=N^2/R$ and velocity $N^2h$, leaving temperature unscaled. Put
\begin{equation*}
L=1/h,\quad \eta=R/N^3,\qquad E=R^2/N^5=\eta L.
\end{equation*}
Then $L\to\infty$, $\eta\to0$, $E$ is bounded. Here and below use $u=(\psi_z,-\psi_x)$ in the new units, $\psi=0$ on the plates. The horizontal mean of $U$ is zero at each height. The equations and budgets are
\begin{equation*}
\Delta^2\psi=T_x,\quad \psi_{zz}|_{\rm walls}=0,\quad u\cdot\nabla T=\eta^2\Delta T,\qquad
\mathbb{E}\int_0^L |D^2\psi|^2 dz\le E,\quad
\mathbb{E}\int_0^L\eta|\nabla T|^2 dz=1.
\end{equation*}
The random horizontal origin is uniform over a period of the lifted solution on the line. $\mathbb{E}$ includes this randomness. In particular the nonnegative flux measure $q=-\eta T_z(x,0)\,dx$ has intensity one, meaning expected mass one per unit length. Write $V=\psi_z(\cdot,0)$.

On unit squares $Q$ with a fixed enlargement $Q^*$ the local estimates, also up to the wall, are
\begin{equation*}
\|D^2\psi\|_{C^{0,1/2}(Q)}\le C(1+\|D^2\psi\|_{L^2(Q^*)}).
\tag{1}
\end{equation*}
Use the odd reflection of both fields at zero, which satisfies the equation distributionally since $\psi=\psi_{zz}=0$. For example, solve for the local forcing by convolution of the derivative of the plane biharmonic fundamental solution with a cut-off bounded temperature. Its second derivatives have kernels bounded by $C/|X|$, with derivatives bounded by $C/|X|^2$ on bounded sets away from zero, giving modulus $Cr(1+|\log r|)$. Apply interior estimates to the remaining biharmonic second derivatives. In particular $\mathbb{E}\sup_{[0,1]}|V'|^2\le C$. We never assume tightness of $V$ from this bound.

\subsection*{Large wall speeds carry little flux in the limit}

For a smooth test near the lower wall, the equation gives
\begin{equation*}
\int \tau(x,0)\,dq=\int (\eta\nabla T\cdot\nabla\tau-\eta^{-1}T u\cdot\nabla\tau)\,dx\,dz .
\tag{2}
\end{equation*}
Use compact horizontal support or take per-period means. If $W$ is $V$ convolved with a smooth probability bump of width $r\ge1$,
\begin{equation*}
\|V-W\|_2\le C\sqrt r,\qquad \|W'\|_2\le C/\sqrt r,
\tag{3}
\end{equation*}
for fixed $r$, $L>2r$. Here the norm includes expectation. To compare two values a distance at most $r$ apart, go vertically to $z\in[r,2r]$, horizontally across and back down. Integrating in $z$ with mass one and applying Cauchy-Schwarz bounds the squared increment by $CrE$. Use cancellation for the differentiated bump.

Take $A\ge1$, $M\ge1$, $\lambda=(W^2+M^2)^{1/2}$ and use
\begin{equation*}
\tau=\rho(W/M)\,g(\psi/(\eta A\lambda))\,\chi(z/(\eta A)),
\end{equation*}
where $\rho$ vanishes up to absolute argument 1 and equals one from 2 on, $g=1$ near zero with support in $(-1/10,1/10)$, and $\chi=1$ up to one and vanishes from two on. Use smooth cutoffs valued in $[0,1]$. In $z\le2\eta A$ one has
\begin{equation*}
|U-V|+|\psi/z-V|+|w|\le C z K(x),\qquad \mathbb{E} K^2\le C
\end{equation*}
by (1). In (2) the diffusive term costs at most $(\mathbb{E}\int\eta|\nabla\tau|^2)^{1/2}$, bounded by
$C A^{-1/2}(1+\sqrt r/M+O(\eta A/M))+C\eta\sqrt A\|W'\|_2/M$
by the product rule. Advection of $\psi$ is zero. Derivatives hitting $W$ cost at most $CA\|W'\|_2(1+(\sqrt r+\eta A)/M)$, using $|U|/\lambda\le 1+(|V-W|+C\eta A K)/M$. In the term from $\chi'$ the simultaneous cutoffs require $|W|\ge M$ and $|\psi/z|\le \lambda/10$, hence $|V-W|+C\eta A K\ge c M$. Its cost is bounded by $CA$ times the expectation of $K$ on this event. Thus the limiting upper bound on the flux with $|W|\ge2M$ tends to zero by choosing first $A$ large, then $r$, then $M$.

\subsection*{Retaining positive intensity}

Write $q(I)$ for mass on an interval. Taking a fixed compact horizontal cutoff in (2) and a vertical cutoff $\chi(z/\eta)$, with the diffusion integrated by parts onto the test, gives
\begin{equation*}
q([j,j+1])\le C(1+|V(j)|+K_j),\qquad \mathbb{E} K_j^2\le C ,
\tag{4}
\end{equation*}
where $K_j$ controls (1) on a fixed enlargement. In this integration the bottom temperature and the normal derivative of the test supply a bounded boundary term. Consequently the expected mass on $[0,1]$ restricted to $|V(0)|>P$ can be made arbitrarily small uniformly in the tail of the sequence. Indeed use the preceding estimate on $\{|W|\ge2M\}$ and on the remainder note that
$|V(0)|\le 2M+|V(0)-W(0)|+\sup_{[0,1]}|W'|$
if there is even one point with $|W|<2M$. The right side has bounded second moment at fixed $r,M$ by (3) and (1). Apply (4).

Use the unit ball of $L^\infty$ in its weak-star topology on each compact box. It is compact metrizable by separability of $L^1$. Together with local $C^2$ convergence, the extended line and the vague spaces of positive Radon measures these give a countable product of Polish spaces, using compatible restrictions on an exhaustion. Further countably many random measures below can be extracted jointly by the same tightness argument. Weak-star restrictions agree since tests extend by zero. For measures use the vague topology on the entire locally compact space, equivalently test by compactly supported continuous functions in the exhaustion interiors. All subsequent conditioning is on the limiting law.
Extract joint weak limits in law on compact sets of $V(0)$ in the extended line, $\psi-z V(0)$ in $C^2$, $T$ weak-star on bounded sets, and $q$ vaguely. The bounds (1)--(4) give tightness, including for any fixed compact interval. The event that the limiting $V(0)$ is finite is invariant under horizontal translation by local increment bounds. On this event use the actual limiting $\psi$. For any compact nonnegative horizontal test the limiting expected $q$ mass on this event is the original expectation. To see this, first insert a continuous cutoff in $V(0)$ of compact support, use uniform integrability from (4), then remove the cutoff by the tail bound. Hence there is positive probability of the finite event, and conditioning on it gives a stationary law with positive finite flux intensity. The same construction permits countably many further nonnegative random measures of uniformly bounded intensities, by diagonal extraction. We can work in an almost surely locally convergent representation by the Skorokhod representation theorem, using the metrizable local spaces just specified.

In this stationary law on the half-plane, $\mathbb{E}\int_0^\infty |D^2\psi|^2<\infty$, the Stokes equation and (1) persist, and
\begin{equation*}
\operatorname{div}(Tu)=0,\qquad
\int \beta\,dq \le C\left(A^{-1}\int\beta\,dx+
 A\int(\beta|V'|+|\beta'|\,|V|)\,dx\right)
\tag{5}
\end{equation*}
for smooth compact $\beta\ge0$ and any $A\ge1$. The interior equation follows by testing the original one, with diffusion integrated onto the test. For (5) take $\beta\chi(z/(A\eta))$ in (2), moving both diffusion derivatives onto the test. The vertical derivative of $w$ tends to $-V'$ at the plate. Horizontal diffusion is $O(A\eta^2\|\beta''\|_1)$. These assertions hold simultaneously by separability. In particular on a sample with $V$ constant the asymptotic flux per unit length must be zero, by a cutoff on $[-m,m]$ supported in $[-2m,2m]$ with bounded total variation, first sending $m$ then $A$ to infinity.

\section{When no open contour is accessible}

In the closed half-plane write $\mathcal{G}$ for the union of components of $\{|\psi|+|\nabla\psi|>0\}$ meeting the plate. Paths in this open set relative to the half-plane can be chosen piecewise smooth and transverse to their crossings of $\psi=0$. A \textbf{regular contour} means a connected component of a regular level at a nonzero value. It is either a simple closed curve or a properly embedded line. Indeed it is a closed embedded one-dimensional manifold without boundary and cannot approach the plate on compact sets.

The limiting $T$ is constant inside every simple closed regular contour. To prove this, take an annular collar of nearby closed curves with the level value as one coordinate. On any smaller collar there is a uniform local $H^1$ bound on the approximating temperatures. In fact use a cutoff $\xi$ of the approximating stream value supported in the collar, extended by zero, and test the steady thermal equation by $\xi^2 T$ there. The advective contribution vanishes and
$\int \xi^2|\nabla T|^2\le 4\int|\nabla \xi|^2$.
The construction is valid by $C^2$ convergence and nonvanishing gradient on the collar. Thus the limit in the collar is locally $H^1$, and by (5) has constant trace on almost every one of its regular circles. Use fixed level coordinates of the limit. After a further subsequence the approximations converge in $L^2$ on almost every circle of a smaller collar. On almost every circle the lower limit of their squared tangential derivative norms is finite by Fatou. Choose one such circle exterior to the specified contour and take the subsequence realizing the finite lower limit. The $L^2$ bound of the arclength derivative controls oscillation over an arc of length $b$ by $C\sqrt b$ by Cauchy--Schwarz. Equicontinuity and $L^2$ convergence give uniform convergence on this fixed circle. Write $c$ for that constant trace and $C$ for this fixed exterior circle. Each approximating temperature solves the advection--diffusion equation with strictly positive diffusivity. The elliptic maximum principle therefore gives
\[
 \sup_{\operatorname{int} C}|T_j-c|\le\sup_C |T_j-c|\longrightarrow0 .
\]
Weak-star convergence identifies $T=c$ almost everywhere inside. No maximum principle for the transport limit is needed. This is a deterministic implication of the convergence and can be repeated with different subsequences.

For some stationary component with positive flux there must be an accessible noncompact contour. Here are the details avoiding any need to assume ergodicity. Use the almost sure intensity of $q$ given by the ergodic theorem and restrict to samples with positive intensity. Suppose first that, on a positive-probability invariant subset, no noncompact regular contour in $\mathcal{G}$ exists. At each point of $\mathcal{G}$ with $\psi\ne0$ choose an intermediate regular value of that sign between zero and its value. Travel to it from the plate by a path in $\mathcal{G}$ transverse to that level. There are finitely many crossings by compactness and transversality. At least one of the closed contours met encloses the point, by parity. Thus $T$ is locally constant wherever $\psi\ne0$ in $\mathcal{G}$.

We use the following estimate on any of the stationary laws above, without assuming $\mathbb{E} V^2<\infty$. On an interval $I$ of length $D$ the quantity
\begin{equation*}
D^{-2}\int_I |V|^2 \longrightarrow 0 \quad\text{in probability as }D\to\infty .
\tag{6}
\end{equation*}
Indeed increments at distances $\le D$ have expected squares $o(D)$ uniformly. Use the argument for (3), splitting the two vertical legs at a fixed height $M$. Their squared costs are at most $C M\mathbb{E}\int_0^M |D^2\psi|^2+C D\mathbb{E}\int_M^\infty |D^2\psi|^2$, with the horizontal leg bounded by the latter term for $D>M$. Now integrate the increment from the left endpoint and use that the endpoint value is finite almost surely. The same vertical splitting gives
\begin{equation*}
\mathbb{E}\int_0^D\left(\frac{|\nabla\psi-V e_z|^2}{D^2}
          +\frac{|\psi-zV|^2}{D^4}\right) dz=o(1).
\tag{7}
\end{equation*}
Here $w=0$ at zero.

Put $b=\psi$ on $\mathcal{G}$, zero elsewhere. This is locally $H^2$, with first and second weak derivatives those of $\psi$ on $\mathcal{G}$ and zero elsewhere. The traces of the function and gradient vanish at the interior boundary. Equivalently, restriction of each locally Lipschitz function that vanishes on this boundary followed by extension by zero is locally Lipschitz, and the derivative vanishes almost everywhere on its zero set. Test Stokes with $\chi^2 b$ for a smooth compact cutoff on the closed half-plane. Its trace vanishes. The forcing term $-\int T\partial_x(\chi^2 b)$ is zero by the constancy just proved, integrating over the intervals on each horizontal slice where $b\ne0$. Green's formula gives $\int\Delta\psi\,\Delta(\chi^2b)=0$, with no plate term since $\Delta\psi=0$ there. This formula also follows by odd reflection and approximation.
Take $\chi=1$ on $[-D,D]\times[0,D]$, supported in the double box with derivatives of orders one and two bounded by $C/D$ and $C/D^2$. Expanding the identity and using (6),(7) and bounded expected energy per width shows $\int\chi^2|\Delta b|^2=o(D)$ in probability. Consequently $\int|D^2(\chi b)|^2=o(D)$ in probability by odd extension and the full-space identity for compactly supported $H^2$ functions. The spatial ergodic theorem on every fixed lower strip forces $D^2 b=0$ almost surely. Thus $V=b_z(\cdot,0)$ is constant, contradicting (5).

It follows that we may choose a deterministic nonzero regular value with positive probability of an accessible noncompact contour on a positive-intensity event. For clarity, if such a line exists at a level $s>0$, it belongs to an unbounded component of $\{\psi>s'\}$ for every $0<s'<s$. For regular $s'$ travel from the plate to this line in $\mathcal{G}$. If all level crossings were closed loops, the endpoint would be enclosed by one, impossible for this unbounded component. The negative sign is treated by reversal. Hence the set of admissible values has positive length on such a sample. Use Sard's theorem, Fubini and, if necessary, replace $\psi$ by $-\psi$. We write $s>0$ and now the equations can have a common sign $\sigma=\pm1$, with $\Delta^2\psi=\sigma T_x$, $u=\sigma(\psi_z,-\psi_x)$. Choose $s$ regular also on every positive integer horizontal height and on each integer vertical line, almost surely. Exclude also the values at all integer grid vertices, a countable set on each sample, using Fubini again. For every fixed integer $D$ the intersections on the designated compact grid segments are then almost surely finite. No moment bound on their number is needed.
All contour events here can be expressed by countable local tests. In regular charts follow a level arc through finite rational boxes. Reaching every larger box is the noncompact condition. Accessibility uses polygonal paths, transversality and compact subarcs. Alternatively these choices may be made in the completed probability space.

\section{A bound on the heat entering below an arc}

We return temporarily to the approximating fields. For each sufficiently large integer $D$ choose fixed $B\ge\sqrt D$, $A\ge B$, put $b_0=\eta A$, $F=\psi/z$ and introduce
\begin{equation*}
\tau=g(\psi/b_0)\rho(F/B).
\end{equation*}
Here $g,\rho$ equal one up to absolute argument one and vanish at two, with bounded derivatives. This new $\rho$ is a low-speed cutoff. Let $m_D$ first denote the projection to the $x$ axis, from $0<z<D$, of the nonnegative density
\begin{equation*}
\eta|\nabla T|\,|\nabla\tau|+\eta^{-1}|u\cdot\nabla\tau|.
\end{equation*}
We show that for any $\delta>0$, parameters can be chosen with
\begin{equation*}
\sqrt D\le B\le A\le C_\delta\sqrt D,\qquad
\limsup\mathbb{E} m_D([0,1])\le\delta.
\tag{8}
\end{equation*}
All limits over the approximations are taken first, at fixed $D,A,B$.

Indeed $\mathbb{E}\int|\nabla F|^2\le4E$ by the $L^2$ Hardy inequality applied to $F=\int_0^1 U(x,tz)\,dt$. Also
\begin{equation*}
\mathbb{E}\int_0^D{\mathbf{1}}_{|\psi|\le 2b_0,\ |F|\le 2B}|\nabla\psi|^2 dz
 \le C b_0(B+\sqrt{DE})+C(b_0/B)^2 E .
\tag{9}
\end{equation*}
On $z<r=b_0/B$ use $\nabla\psi=F e_z+z\nabla F$. For the rest integrate by parts with $\psi$ clipped to $[-2b_0,2b_0]$ on $r<z<D$, without restricting $F$. The bulk costs $C b_0\sqrt{DE}$. Put $e(x)=\int_0^D |D^2\psi|^2 dz$. At the two bounding heights replace $\psi_z$ by $V$ at cost $C b_0\sqrt{D e(x)}$. The two clipped factors agree whenever $|V|>2B+\sqrt{D e(x)}$, since $|F-V|\le \sqrt{D e(x)}$. This bounds the remaining trace difference as claimed. Thus the diffusive part costs at most $C((B+\sqrt D)/A)^{1/2}+o(1)$ in mean.

Advection differentiates only $\rho$, and $u\cdot\nabla F=-wF/z$. Its contribution is confined to $z\le 2b_0/B$, with $B\le|F|\le2B$. Using (1) and local convergence of the Taylor expansion at zero in mean, its expectation is at most
\begin{equation*}
C(A/B)\,\mathbb{E}[|V'|{\mathbf{1}}_{B/2\le |V|\le 3B}]+o(1).
\end{equation*}
Indeed $|w|/z$ differs from $|V'|$ by at most $C\sqrt z K$ by (1), and $|F-V|\le zK$ with $K$ bounded in second moment. Take $A/B$ sufficiently large, then choose $B$ among a sufficiently long fixed list $4^j\sqrt D$. The bands have bounded overlap and $\mathbb{E}|V'|\le C$. Take common subsequences on which choices stabilize or the individual band integrals converge at every $D$. This proves (8).

These measures can be added to the limiting law for the countably many $D$ and a sequence $\delta\downarrow0$, with intensities bounded by $\delta$ before conditioning, by lower semicontinuity. The choices can equivalently be made by further joint extraction after the fields in \S\S{}1--2 have converged. All subsequent restrictions to positive probability events will use estimates unconditional or divided by a fixed positive probability.

\subsection*{Passage to a finite family of caps}

Consider paths from distinct wall points to a regular noncompact $s$-contour. We use pairwise disjoint simple short \textbf{access paths} with no noncompact $s$-level before their endpoints, transverse to all zero crossings and meeting the final contour transversely from $\psi<s$. The open paths avoid the wall and remain below a fixed height. Locally each path has a thin smooth family of neighboring such paths with disjoint interiors, varying also the bottom point. At the bottom use a nonzero $V$ and an initially vertical path. Suppose two of the endpoints lie on the same component of the contour cut by $z<D$ in a finite window. Their connecting subarc, the access paths, and the wall interval form a simple cap. No monotonicity in either coordinate is required. Throughout (10) the closure of each cap, including its access paths, lies in $J\times[0,D)$ and meets $z=0$ only along its bottom edge. Distinct such contour arcs have no intersections with the access paths except at their own designated endpoints.

For a family of caps with disjoint closures in an open horizontal window $J$ of finite length, the following bound holds on the limit sample,
\begin{equation*}
\sum_{\rm caps}\int_{I^\circ}\rho(V/B)\,dq
\le C_* A\,\#\{\text{caps}\}+m_D(\overline J).
\tag{10}
\end{equation*}
Here $I$ is the bottom interval and $C_*$ depends only on a uniform bound for the number of zero crossings of the short paths, including the initial zero. To prove it, first retain compact subsets of the open intervals. Perturb each short path in its family, ending on the corresponding approximating level curve. Regular compact arcs persist in a collar by $C^2$ convergence. Keep the perturbed caps disjoint and inside the window and keep the compact bottom subsets. The side flux of $\tau(uT/\eta-\eta\nabla T)$ on the level arc vanishes by support. On each access path the advective cost is bounded by $\eta^{-1}\int_{|\psi|\le 2b_0}|d\psi|\le C_* A$ by transverse monotone passages through zero and uniform convergence. The conductive cost tends to zero for a suitable choice from the thin family, since on compact sets $\eta\int|\nabla T|\to0$ along an almost sure subsequence. This last convergence follows by the gradient energy and a further subsequence, and integration over the neighboring paths uses a bounded change of variables in each fixed family. The divergence theorem and the definition of $m_D$ prove the bound before passage to the limit. Use compactly supported continuous lower tests on the bottom, vague convergence on the lower tests and the closed-window upper bound for the measures. Exhaustion proves (10). This argument requires no uniform thickness of path neighborhoods.

\section{Selecting side curves}

Work under the stationary law conditional only on finite limiting $V(0)$. The following constants may depend on this law. There is a fixed integer cell width $p$, a height $H$, and a measurable choice rule equivariant under grid translations giving marked cells of positive probability on the grid $[jp,(j+1)p]$. A mark meets the following requirements.

\begin{itemize}
\item There is one short access path in the middle part of the cell, of height below $H$, to the first noncompact $s$-contour, with the properties in \S{}3. The number of zero crossings and the local $C^2$ norm of $\psi$ in the cell up to $H+3$ are bounded by a fixed constant. Leave a margin of at least two units between the path and the sides of the cell.
\item In each flank of the cell, strictly to either side of the entire short path, the $q$ mass is at least $a>0$. In the cell below height $H$ the integral of $|\Delta\psi|^2$ is at least $a$. At most a fixed number $J_*$ of connected regular level charts in the cell enlarged by one cover all its $s$-points up to height $H$. Each chart uses one connected arc in the enlargement.
\end{itemize}

To justify these requirements, work on the positive-probability event in \S{}2 with a noncompact accessible line and positive flux intensity. First take a polygonal path inside the open set away from its initial wall segment, erase loops and smooth its corners in disjoint small disks. A compact simple path in $\mathcal{G}$ can be made transverse to zero and to $s$, starting vertically at a point with $V\ne0$. For example make a small smooth displacement away from the initial segment and use regularity at the crossings. Before the first noncompact encounter, any compact contours crossed have been exited because they cannot contain the noncompact line. Thus the approach is from below the level. The intensity is positive on both half-lines by the ergodic theorem. Also some bounded box has positive integral of $|\Delta\psi|^2$. Indeed on the invariant event $\Delta\psi=0$ everywhere, the odd extension is harmonic. Its Hessian is harmonic on the plane and its expected squared norm at a fixed point on this event is $O(1/r)$ by the disk mean value inequality at radius $r$ and the finite vertical energy per width. Thus it vanishes, inconsistent with (5) at positive intensity. Finite level charts suffice by compactness and regularity. Enlarge a cell centered at the origin to capture these data, decreasing $a$ and increasing the bounds as necessary. A countable union gives some fixed choices of positive probability, and stationarity translates the cell. Families of possible paths may be enumerated using piecewise smooth approximations and transverse terminal crossings followed to an exact endpoint. This rule need only commute with grid shifts. The noncompactness test can depend on the whole sample. In particular the marks do not have to be independent.

Take $D$ tending to infinity in multiples of $10p$ and use blocks of length $D$, with ten equal slots. For some fixed $c_0,b_1>0$, the event of at least $c_0D$ marks in each slot has probability at least $b_1$ for all sufficiently large $D$. This follows by the ergodic theorem for grid shifts, because the limiting nonnegative mark density has positive expectation. In a block call the following two quantities small if their sum is at most $\epsilon_D\to0$,
\begin{equation*}
D^{-2}\int_{\rm block} |V|^2\,dx,\qquad
D^{-1}\int_{\rm block}\int_{D/4}^\infty |D^2\psi|^2\,dz\,dx.
\tag{11}
\end{equation*}
Take $\epsilon_D$ sufficiently slowly decreasing. By (6) and integrability we may require (11) as well, retaining probability at least $b_1/2$. Such blocks are called good.

Use the window $[0,nD]$ of $n$ consecutive blocks, $n\to\infty$ first at fixed $D$. Cut the noncompact regular contours by the open rectangle of this width and height $D$. Only arcs containing marked endpoints matter. Each such arc has ends on the top or vertical sides. There are finitely many boundary intersections by the regularity choices, with corners avoidable by the same choice of $s$. Each short path has its own cell and meets only the designated arc among all these arcs. If the number of marked endpoints on an arc exceeds one, take the cap between the leftmost and rightmost by bottom order. For distinct arcs the resulting bottom intervals are disjoint or nested. Interlacing would force an intersection by planar separation. Caps with disjoint bottom intervals have disjoint closures, because their other boundary pieces are disjoint and go into the open half-plane.

For fixed large $K$ call a cap long if its closed interval contains at least $K\sqrt D$ marks, counted at the bottom points of the paths. Take inclusion-maximal long caps. For every mark strictly between the two endpoints its two flanks lie in the open interval, and the endpoint marks each have one such flank. For large $D$ the cutoff in (10) is one on these flanks. Hence the sum on the left in (10) is at least $a$ times the number of covered marks. Take $K$ larger than $2C_* C_\delta/a$ in (8),(10). Discard every mark covered by a maximal long cap. At most $2m_D(\overline J)/a$ marks are discarded. Of the remaining marks also discard every one on an arc leaving by a vertical side. This last count is at most $K\sqrt D$ times the number of level intersections on the two vertical sides. For fixed $D$ the expected fraction so lost tends to zero with $n$, by tightness of these finite counts and the deterministic bound on the mark density.

Choose $\delta$ small enough, depending only on the fixed mark and block constants and the conditioning probability. A block loses eligibility if either slot 2 or slot 9 is left with fewer than $c_0 D/2$ marks. By the preceding count and (8), the expected number of eligible good blocks is at least $c_1 n$ for some $c_1>0$ for large $D$ and then large $n$. From each such block select one of the remaining marks uniformly in each of slots 2 and 9. No two selected marks can lie on the same arc. In fact between any two of the selection slots there is at least one whole slot of a good block, containing $c_0D>K\sqrt D$ original marks. For slots 2 and 9 of one block use slot 5 of that same block. For consecutive selected blocks use slot 10 of the earlier one. If the two endpoints lay on one rectangle arc, its cap between extreme marks would be long and both would have been discarded. Each arc has conditional probability at most $C/\sqrt D$ of being used, since at most $K\sqrt D$ candidate marks remain on it and the selection probability per candidate is at most $2/(c_0D)$. Constants here and below may depend on $\delta,K$ once fixed.

Make exactly one pair per eligible good block $[b,b+D]$, using the two selections of that same block. No pair spans different blocks. Since $D$ is a multiple of $10p$, every slot consists of whole cells. The bottom interval $I_b$ from $x_2$ to $x_9$ satisfies
\[
 x_2\in b+[0.1D,0.2D],\qquad x_9\in b+[0.8D,0.9D].
\]
Every slot-5 cell of this block has base in $b+[0.4D,0.5D]$, at distance at least $0.2D$ from both endpoints for every possible draw.

Each selected endpoint has two arms leading to the top of the rectangle. Join the short path to one of them. For the left mark choose the arm for which the interior on the right of the directed path from bottom to top is the sublevel side $\psi<s$. For the right mark choose the one with sublevel on the left. There is one choice of each because the two arms have opposite level orientations. The two resulting bottom-to-top crosscuts, the bottom interval and the top interval enclose the region $\Omega_b$, denoted by $\Omega$ when the block is understood. All chosen crosscuts are simultaneously disjoint. Their short paths lie in different cells and meet the family of noncompact level arcs only at their designated endpoints. The chosen arms lie on distinct rectangle arcs by the slot count, so cannot meet. A simple crosscut separates the rectangle into two components by the Jordan curve theorem. Every later crosscut in bottom order starts on the right and remains in that component until reaching the top. Thus top and bottom orders agree, and the regions between successive paired cuts have disjoint interiors. To spell out why excursions cause no exception, write $L_i,R_i$ for the components to the left and right of crosscut $i$, numbered by bottom order. For $i<j$, the interior of cut $j$ lies in $R_i$ by connectedness and disjointness, and cut $i$ lies in $L_j$. Consequently $R_j\subset R_i$ since this connected set misses cut $i$ and meets the right edge in its closure away from the corners. Likewise $L_i\subset L_j$. The region for a within-block pair of consecutive cuts is contained in $R_i\cap L_{i+1}$ and hence misses $R_k$ for $k\ge i+1$. The horizontal projections may overlap. The region contains the full bottom span between the selected points at the plate, but need not stay in the same block at positive height. We do not use a graph representation or bound the length of an arm.

\section{Boundary integrals on long and folded streamlines}

Here is the side estimate independently of the temperature and cap selection. Let $\psi$ be stationary under horizontal translations, $C^2$ up to the plate with zero trace, satisfying (1) and finite expected Hessian energy per unit width on the half-plane. For a fixed regular value $s$ let $\Gamma=\{\psi=s\}$. Write $\mathcal{I}$ for expectation per horizontal unit of integration over $\Gamma$ against arc length. Then
\begin{equation*}
\mathcal{I}\big({\mathbf{1}}_{1\le z\le D}|\nabla\psi|\,|\Delta\psi|\big)
=o(\sqrt D).
\tag{12}
\end{equation*}
The estimates are also valid using the stationary mean over horizontal windows with bounded enlargements. We give details since an estimate obtained by imposing a finite second moment on $V$ would lose the intended application.

On $z\ge1/2$ put $F_s=(\psi-s)/z$. In $\psi/z=\int_0^1\psi_z(x,tz)\,dt$ the two derivatives involve averages of $\psi_{xz}$ and $t\psi_{zz}$, respectively. Hardy's inequality controls both, and the derivative of $s/z$ is square integrable on this range. The quantities $|\nabla F_s|^2+z^2|D^2 F_s|^2$ have integrable vertical expectation by Hardy and
$D^2\psi=zD^2F_s+e_z\otimes\nabla F_s+\nabla F_s\otimes e_z$.
Let $e_r$ be their expected integral over $r/2<z<4r$ for dyadic $r\ge1$. In particular $e_r\to0$. On $r\le z\le2r$,
\begin{equation*}
\mathcal{I}(|\nabla\psi|)\le C\sqrt{r e_r},\qquad
\mathcal{I}(|\nabla\psi|^2)\le C r e_r .
\tag{13}
\end{equation*}
To verify this, integrate by parts the derivative of a smooth approximation to $\operatorname{sgn}(F_s)$ against $\nabla F_s$, then against $|\nabla F_s|\nabla F_s$, with a positive cutoff equal to one on the indicated strip, supported on the enlarged strip and with derivative $O(1/r)$. Use smooth sign functions with derivative $2\epsilon^{-1}\rho_0(\cdot/\epsilon)$ for a nonnegative smooth unit-mass bump supported in $(-1,1)$. With compact cutoffs the zero set has a finite cover by regular coordinate charts on which $F_s$ is a coordinate. Localize by a partition of unity and integrate in this coordinate first. The complement is bounded away from zero. This avoids any limit across the sharp edges of a strip. The two coarea limits give twice the level integrals of $|\nabla F_s|$ and $|\nabla F_s|^2$. The right sides per width are bounded respectively by the integrals of
$C(|D^2 F_s|+|\nabla F_s|/r)$ and
$C|\nabla F_s|(|D^2 F_s|+|\nabla F_s|/r)$.
This follows first with a broad smooth horizontal cutoff, whose derivative costs vanish per width by integrability. Use Fatou and regular charts for the level limit. Multiply by $O(r)$ and $O(r^2)$ since on $\Gamma$, $\nabla\psi=z\nabla F_s$. Indeed the two volume bounds before multiplication are $O(\sqrt{r}\sqrt{e_r}/r)$ and $O(e_r/r)$ by Cauchy--Schwarz on the enlarged strip. The two factors just stated give (13).

For a unit square $Q$ let $b_Q^2$ denote the integral of $|D^2\psi|^2$ on a fixed larger square with reflected values if needed, and put $m_Q=\int_{\Gamma\cap Q}|\nabla\psi|$. A sign test as above on a two-unit enlargement $Q'$ gives
$m_Q\le C(\sup_{Q'}|\nabla\psi|+ b_Q)$.
Also
\begin{equation*}
m_Q^2\le C\left(m_Q+b_Q^2+
\int_{\Gamma\cap Q}|\nabla\psi|^2\right).
\tag{14}
\end{equation*}
Indeed if the supremum is at most $C_0(1+b_Q)$ the assertion follows by considering $m_Q\le1$ and $m_Q>1$ separately, or absorbing a multiple of $m_Q b_Q$. Otherwise (1) and a large $C_0$ imply that the gradient has a fixed component along one unit direction of size comparable to its supremum everywhere on $Q$. Every line in this direction intersects the convex square in an interval and the function is strictly monotone on it. Orthogonal projection onto the transverse axis is therefore injective on the level in the square, and its inverse has bounded slope by the component bound. The total projected length is at most $\sqrt2$, even for disconnected pieces. Cauchy--Schwarz gives (14). Smooth cutoffs up to the plate are allowed in the first test by reflection or including the boundary term bounded by the same supremum.

The integral in (12) on the square is at most $C m_Q(1+b_Q)$. Sum over a dyadic strip, taking means. The sum per width of the expected $b_Q^2$ is bounded and tends to zero on high strips, by bounded overlap. By (13),(14) the sums of $m_Q$ and $m_Q^2$ in this sense are $o(\sqrt r)$ and $o(r)$, respectively. Apply Cauchy-Schwarz to the sum of $m_Q b_Q$. Summing the resulting dyadic bounds proves (12).

\subsection*{Near the plate and outside the chosen bottom intervals}

Define $K_j=1+b_{Q_j}$ on the bottom squares, with a fixed enlargement so that
\begin{equation*}
\sup_{Q_j}|\nabla\psi-V(j)e_z|+\sup_{Q_j}|\Delta\psi|\le C K_j .
\end{equation*}
If $|V(j)|$ is larger than a sufficiently large constant times $K_j$ and $\Gamma$ crosses $Q_j$ for $s>0$, then $V(j)>0$ and throughout the vertical unit column on this square $\psi_z>0$. On a selected arm with the sublevel side inside, a crossing must have the region immediately below it. Moving vertically down to zero encounters no other level crossing. A short access path could interfere only in a selected endpoint cell where the field is bounded by construction. Consequently such a square contributing to the selected side integral either meets an endpoint cell (allow a fixed margin in the choice of marks), or projects onto the bottom interval of an eligible good block, up to grid endpoints. More explicitly, away from the endpoint cells, a crossing projects into the interior of that interval by following the vertical line down inside the region.

For squares with bounded ratio, the total side cost per square is at most $C K_j^2$. For the rest, before the random choice, we need only consider squares projecting into eligible good blocks, where it is bounded by $C K_j(K_j+|V(j)|)$ by the sign test. Over these blocks the sum of $|V(j)|^2$ is at most
$C n\epsilon_D D^2+C\sum K_j^2$ using (11) and unit increments. Thus the total expected eligible cost below height one before selection, divided by $nD$, is $o(\sqrt D)$ by Cauchy-Schwarz. This gives an envelope fixed before sampling. Charge its restricted line integral to each rectangle arc, then use conditional expectation, since each arc enters the choice at most once. Multiplying by the selection probability bound and using (12) for the rest gives
\begin{equation*}
\frac1{nD}\,\mathbb{E}\sum_{\text{selected arms}}
\int |\nabla\psi|\,|\Delta\psi|\,d\ell=o(1)
\tag{15}
\end{equation*}
uniformly for large windows. The ratio restriction in this argument is imposed only on squares that can contribute for some permitted choice.

One further geometric consequence controls the upper cutoff. At a point of a selected region whose horizontal coordinate is outside its bottom interval and outside the two short-path cells, follow the vertical segment down to its first exit. At almost every such horizontal position crossings are transverse, by one-dimensional Sard on the curves. At the exit height $z_0$ the value is $s>0$, with $\psi_z<0$ because the region lies above this crossing on the sublevel side. Therefore
\begin{equation*}
 |V(x)|\le\sqrt D\left(\int_0^D |\psi_{zz}(x,r)|^2\,dr\right)^{1/2}.
\end{equation*}
For $V\ge0$ compare to the derivative at the crossing. For $V<0$ compare to $\psi(x,z_0)/z_0>0$. In the selected blocks use (11) instead. More explicitly, put $W=nD$ and $P=\operatorname{proj}_x(\bigcup\Omega)$. After subtracting $Ve_z$ and $zV$ in (7), the remaining linear profiles cost at most
\[
\frac{C}{WD}\,\mathbb E\int_P |V|^2\,dx
\]
because the disjoint regions occupy vertical length at most $D$ in each column. The selected blocks contribute $O(\epsilon_D)$ by (11) and all other columns contribute $O(1)$ by the preceding bound and (1). This proves
\begin{equation*}
\frac{1}{nD}\mathbb{E}\sum_\Omega\int_{\Omega\cap\{z>D/4\}}
    (D^{-2}|\nabla\psi|^2+D^{-4}|\psi|^2)\,dx\,dz=O(1).
\tag{16}
\end{equation*}
Here $O(1)$ suffices since the mean curvature energy above $D/4$ tends to zero.

\section{The energy in the selected regions}

Take a smooth cutoff $\chi$ equal to one on $[0,1/4]$, supported below one, and with $\int_0^1\chi=0$. It has a bounded negative part. Write $\chi_D(z)=\chi(z/D)$. Its primitive $P_D$ from zero vanishes at both ends and is bounded by $Cz$. Per region take a smooth factor $0\le\gamma\le1$ that vanishes in a neighborhood of both short paths and equals one outside their two endpoint cells below $H+2$. It can be taken equal to one above $H+2$ everywhere, and with bounded first two derivatives by the fixed margins. For instance multiply two factors each killing the inner part of its endpoint cell up to height $H+1$ and equal to one off the enlarged inner rectangle. Put $B(x)=\gamma(x,0){\mathbf{1}}_{I}(x)$ where $I$ is the bottom interval of this region. It is smooth. For fixed large $M$ let $\zeta$ be smooth, supported below one and equal to one near zero. Use the test
\begin{equation*}
 h=\sum_\Omega\left\{\chi_D\gamma(\psi-s){\mathbf{1}}_{\Omega}
                         +s B(x)\zeta(z/M)\right\}.
\tag{17}
\end{equation*}
It vanishes at the plate. The second term is extended over the whole half-plane. The first is continuous across the arms since $\psi=s$ there. In the distributional Laplacian its extra measure has absolute value bounded by $C|\nabla\psi|$ times arc length. For $f=\chi_D\gamma(\psi-s)$ in the open half-plane the formula is
\[
\Delta(f{\bf1}_\Omega)={\bf1}_\Omega\Delta f-(\partial_\nu f)\,d\ell_{\rm arms},
\]
where $\nu$ is the outward normal. There are no corner atoms. Indeed apply Green's formula inside each piece, where the function has zero boundary value along the cut. There is no contribution of this kind along the short paths or at the top.

We have $\int\Delta\psi\,\Delta h=-\sigma\int T h_x$, where the left integral includes the side measures. For justification extend $h$ oddly below the plate and use even smooth approximate identities on the full plane with odd reflection of $\psi,T$. The Laplacian of $h$ is locally a finite measure and has no plate mass by trace zero and matching reflected first derivatives. The left side passes to the limit by continuity of $\Delta\psi$ and the right by $L^1$ convergence of first derivatives. Both full-plane integrands are even, so division by two merely removes the reflected copy. In the interior, with $A=\chi_D\gamma$, the product rule gives
\[
\Delta\psi\,\Delta[A(\psi-s)]
 = A|\Delta\psi|^2+\Delta\psi\,[2\nabla A\cdot\nabla\psi+(\psi-s)\Delta A].
\]
The last two terms and the interface measure are estimated separately below.

On the force side the terms from $\partial_x\gamma$ and $B'$ cost at most $C n(1+M)$ by the bounded fields in endpoint cells, $|T|\le1$ and the fixed margins. The remaining terms are $\int_\Omega\chi_D\gamma wT$. The divergence law (5) gives
\begin{equation*}
\int_\Omega\chi_D\gamma wT=-\int_\Omega P_D\, T u\cdot\nabla\gamma.
\end{equation*}
Indeed $w=-\sigma\psi_x$ and $P_D(z)=\int_0^z\chi_D(r)\,dr$ vanishes near the top because $\int_0^D\chi_D=0$. Test $\operatorname{div}(Tu)=0$ directly against $P_D\gamma$ localized to $\Omega$. No derivative of $T$ is taken. Along an arm, a cutoff across an $\epsilon$-strip has advective derivative $O(1)$ by tangency, and its error tends to zero with the area for each fixed finite window. In fact, writing $d$ for signed distance on a regular chart, $|u\cdot\nabla d|\le C|d|$ gives
\[
\int_{0<d<\epsilon}|T P_D\gamma|\,|u\cdot\nabla d|\,C/\epsilon
\le C_{\rm window}|\{0<d<\epsilon\}|\longrightarrow0 .
\]
The strip limit is taken for each realization on finitely many compact charts before expectation or any large-window limit. No uniform bound on chart constants is used. The endpoints are cut off by $\gamma$ or $P_D$. The same conclusion at the plate follows from $P_D=O(z)$. Thus no trace of $T$ is required. The right integral is bounded by a fixed constant per region. The short paths have zero weight by construction of $\gamma$.

Normalize all estimates by $nD$ and take expectations. The side measures cost $o(1)$ by (15). For $D/4>H+2$, $\chi_D=1$ wherever $\gamma$ varies, so $\nabla\chi_D\cdot\nabla\gamma=0$. On the two endpoint cells below $H+2$ the mark bounds the full $C^2$ norm. Hence for each region
\[
\int_\Omega|\Delta\psi|\left(2|\nabla\gamma||\nabla\psi|+|\psi-s||\Delta\gamma|\right)
\le C_s\,2p(H+2).
\]
There are at most $n$ regions, giving $O_s(1/D)$ per width. The pairing is linear in $h$, so different summands of (17) produce no mixed terms. We estimate the correction as a separate pairing, without squaring the full test. Terms involving $\chi_D',\chi_D''$ cost $o(1)$ by (16), Cauchy-Schwarz and the vanishing expected Hessian energy above $D/4$. In the correction term, since the bottom intervals are disjoint, the mean squared $L^2$ norm of its Laplacian divided by $nD$ is at most
$C_s(M^{-3}+M/D)$, from the second vertical derivative on the intervals and the second horizontal derivative near endpoints. The energy bound and Cauchy-Schwarz control its pairing by $C_s(M^{-3/2}+\sqrt{M/D})$. In particular if $e(D)=\mathbb E\int_{D/4}^\infty |D^2\psi|^2\,dz$, the high commutators cost $O_s(\sqrt{e(D)})$ by (16), including a squared constant-term cost $O_s(D^{-3})$. The negative part of $\chi_D$ costs $O(e(D))$. The forcing costs $O((1+M)/D)$. Thus
\begin{equation*}
\frac1{nD}\mathbb{E}\sum_\Omega\int_{\Omega\cap\{z<D/4\}}
        \gamma\,|\Delta\psi|^2\,dx\,dz
  \le C_s M^{-3/2}+o(1),
\tag{18}
\end{equation*}
where first $n$ is taken large at fixed $D$ and then $D\to\infty$ at fixed $M$.

Finally condition on all data before the uniform draws. Consider each original marked cell in slot 5 of each eligible good block $[b,b+D]$, regardless of whether its own mark was discarded. Take its open rectangle below $H$. The midpoint of its base lies strictly inside $I_b$. A small disk about this point misses the other compact sides of the Jordan curve bounding $\Omega_b$ and both endpoints of $I_b$. Its lower half lies in the unbounded component, so its upper half lies inside $\Omega_b$ by Jordan separation. If no selected arm meets the rectangle, then the rectangle misses the interior boundary of $\Omega_b$. Indeed the short paths and their cutoff neighborhoods stay in their own endpoint cells, and the top is above $H$. Connectedness gives containment, and $\gamma=1$ throughout the rectangle.

Each selected arm is a subarc of a selected rectangle arc. Any intersection point in this cell belongs to a covering chart with connected level piece inside the open window, since the enlarged cell is inside the window for large $D$. Thus the arm's rectangle arc must contain that piece. Ignoring compact contours leaves a fixed list of at most $J_*$ possible rectangle arcs for this cell. Loss implies selection of an arc on the list. Each such event has conditional probability at most $C/\sqrt D$ by the mark count in Section~4. A union bound for this single cell gives loss probability at most $C J_*/\sqrt D$, even with arbitrary horizontal excursions.

Each surviving rectangle contributes at least $a$, since its boundary has area zero. Sum the survival indicators in conditional expectation. Neither independence nor simultaneous survival is required. There are at least $c_0D$ original marks in slot 5 per eligible block, with at least $c_1 n$ such blocks in expectation. The resulting lower bound per width is $a c_0 c_1(1-CJ_*/\sqrt D)$. Take $n\to\infty$ at fixed large $D$, then $D\to\infty$ at fixed $M$, then $M\to\infty$. This contradicts (18) and proves the steady theorem. The argument supplies no uniform rate.
\clearpage
\section*{\color{sea}Part II. Heat transport along wall trajectories}
\renewcommand{\theequation}{II.\arabic{equation}}
\section{Problem and results}
Take the layer of unit height with one or two periodic horizontal
coordinates. We write $u=(u_h,w)$ and put $R=Ra$. The equations are
\begin{equation}
 -\Delta u+\nabla P=R T e_z,\qquad \nabla\cdot u=0,\qquad
 \partial_t T+u\cdot\nabla T=\Delta T .
 \label{eq:system}
\end{equation}
At the plates impose $w=\partial_z u_h=0$,
$T|_{z=0}=1$ and $T|_{z=1}=0$. Fix the spatial mean of $u_h$
to be zero. A bar denotes normalized horizontal averaging. Put
\[
 N=Nu=1+\limsup_{t\to\infty}\frac1t\int_0^t\int_0^1\ov{wT}\,dz\,dt' .
\]
Here the integrand is evaluated at time $t'$. Use data with
$T_0-(1-z)\in L^2$. We use the mild solution continuous in $L^2$ for the temperature perturbation. Our benchmark is the infinite-Prandtl case of
\DJLW, equations (4) and (8). We will obtain the preliminary
bounds used below directly. The coefficient in the following theorem is
uniform also when periods and data vary with $R$.

\begin{theorem}\label{thm:global}
For both horizontal dimensions,
\begin{equation}
 \limsup_{R\to\infty}\frac{N}{R^{2/5}}
 \ \le\
 \left(\sqrt{\frac{17}{320}\cdot\frac{191}{256}}\,
                \frac{r_*^2}{\sqrt{12}}\right)^{3/5}<0.1498786 .
 \label{eq:main}
\end{equation}
The constant from the one-dimensional heat equation is
\[
 r_*=\frac{2}{\sqrt{\pi}}\sum_{j\ge0}
 \big(2\sqrt{2j+1}-\sqrt{2j}-\sqrt{2j+2}\big).
\]
\end{theorem}
\noindent
The coefficient concerns the upper limit. It is not asserted for each
finite $R$.

\subsection{Two estimates that yield the theorem}
We use a stationary law of time translates at fixed $R$, with
expectation $\mathbb E_0$, realizing the chosen upper limit in $N$.
We also average over a uniformly chosen point on a plate and give
the two plates equal probabilities. Denote this augmented expectation
by $\EE$. Use distance $z$ from the selected plate and velocity $w$
pointing into the fluid when treating either plate locally.
Define the root mean square strain $F$ and its square root $s$ by
\[
 F^2=\EE |w_z(0)|^2,\qquad s=\sqrt F .
\]
We need estimates only in the regime $N\ge R^{3/8}$.

\begin{theorem}[Thermal estimate]\label{thm:thermal}
Along any such sequence with $R\to\infty$,
\begin{equation}
 \frac N{\sqrt F}\le q_*+o(1),\qquad
        q_*=\frac{r_*}{12^{1/4}} < 0.46089 .
 \label{eq:qstar}
\end{equation}
The more detailed bound \eqref{eq:area} below retains the effect of
time ordering along the plates.
\end{theorem}

\begin{theorem}[Mechanical estimate]\label{thm:stokes}
Along the same sequences,
\begin{equation}
 \frac{F^2}{R^{4/3}N^{2/3}}\le
             \frac{17}{320}\,\frac{191}{256}+o(1).
 \label{eq:st}
\end{equation}
\end{theorem}

\noindent
Substitution gives Theorem~\ref{thm:global}. Sequences with
$N<R^{3/8}$ give a vanishing ratio in \eqref{eq:main}.
The thermal estimate uses the full temperature dynamics.
The mechanical estimate uses Stokes, the temperature range and
the mean flux law. All numerical certificate details for the latter
are in Section~\ref{sec:cert} and the companion \texttt{verify.py}.
The script checks polynomial signs using integer arithmetic. The
heat equation and the limiting arguments are proved here analytically.

\paragraph{Context.}
The reduction to heat flow along a boundary is related to the
boundary layers of steady rolls, for example the asymptotic and
numerical work discussed by
\href{https://arxiv.org/abs/2007.02530}{Wen et al.}
We need no roll geometry or steadiness. We use the one-dimensional
heat flow to construct a test function. The actual temperature need
not have the form of the test. Throughout, $C$ denotes a positive
constant whose value can change. Dependence on a parameter is
indicated by a subscript.

\section{Averages, regularity and scaling}\label{sec:data}
We record the facts used to pass to stationary averages.
At fixed $R$ and periods, test the temperature equation by
$(T-1)_+$ and $-(-T)_+$, or smooth approximations. Both have
zero trace and advection integrates to zero, so both positive
parts decay in $L^2$ by the vertical Poincar\'e inequality.
This gives a late $L^2$ bound on $T$. Extend
$\theta=T-(1-z)$ oddly with vertical period two. The horizontal and
vertical velocities are respectively even and odd, and
\[
 \theta_t-\Delta\theta=w-\nabla\cdot(u\theta).
\]
The extension satisfies this equation by testing against the odd
parts of smooth tests. With $k$ the horizontal wave vector and $q$
the signed vertical frequency, the velocity multiplier on $\theta$ is
\[
 \frac{R}{(|k|^2+q^2)^2}(-kq,|k|^2).
\]
Only $|q|\ge\pi$ occurs. Thus velocity gains two derivatives. At fixed parameters this takes $L^2$ to $H^2\subset L^\infty$, so $\theta\mapsto u\theta$ is locally Lipschitz on $L^2$. In the mild equation the divergence heat operator has $L^2$ norm $O(t^{-1/2})$. Contraction on a short time interval gives local existence and uniqueness. The iteration below on shorter intervals gives positive-time smoothing. Apply the preceding truncation tests from positive time and use continuity at zero. The resulting $L^2$ bound gives global continuation.
If $\theta$ is bounded in $H^a$, $a\ge0$, then $u\theta$ is
bounded in $H^a$ by Sobolev multiplication in dimension at most three.
Using the heat semigroup over a unit interval gains a half derivative,
with integrable singularity $t^{-3/4}$ for the divergence term.
Iteration and the equation give bounds also for all time derivatives
at late times. These compactness bounds may depend on $R$ and the
periods. Uniform spatial continuity at fixed parameters, together
with the $L^2$ decay, now gives $-\eps\le T\le1+\eps$ at sufficiently
late times for each $\eps>0$.

For this extraction only, keep $R$ and the periods fixed and sample a time uniformly from the retained interval. No bound on the compactness constants is used in the estimates as $R\to\infty$.
Take time intervals realizing the upper limit, discarding initial
portions of vanishing relative size so that their left endpoints tend
to infinity. On every fixed compact interval the laws of the time
translates are precompact in smooth norms by the preceding bounds.
A subsequence on enlarging intervals gives a law on entire smooth
solutions, invariant under time translation by the negligible
endpoint fractions. It has $0\le T\le1$ and realizes the desired
mean flux. This also justifies all differentiations and integrations
in stationary averages below. The dependence of a test on both past
and future is allowed under this law.

\paragraph{Exact identities.}
Use the original bottom coordinate for these formulas. Testing
Stokes by $u$, testing the heat equation by $T$, and taking the
horizontal and stationary mean of the latter equation give
\begin{align}
 \EE_0\int_0^1\ov{|\nabla u|^2}\,dz&=R(N-1),&
 \EE_0\int_0^1\ov{|\nabla T|^2}\,dz&=N,\nonumber\\
 \EE_0\ov{wT}(z)-\partial_z\EE_0\ov T(z)&=N
                  &&(0\le z\le1).
 \label{eq:bud}
\end{align}
Indeed the left side of the last identity is constant and has the
specified integral. This fixes both mean plate fluxes, including the
boundary term in the temperature test.

\paragraph{Uniform bounds near a plate.}
In distance coordinates use $c=1-T$ at the lower plate and $c=T$
at the upper one. Thus $c(0)=0$ and $\EE c_z(0)=N$.
With $\ell_R=1+\log R$ we use
\begin{align}
 \|\nabla u\|_\infty&\le C R,&
 \|\nabla^2 u\|_\infty&\le C R\ell_R,\nonumber\\
 |u_h(z)-u_h(0)|+|w(z)-z w_z(0)|&\le C R\ell_R z^2 .
 \label{eq:taylor}
\end{align}
Here and below take $R$ sufficiently large. To see uniformity in the
periods, on each dyadic frequency annulus of radius $D\ge1$
the differentiated multiplier of order $j$ has kernel of $L^1$
norm at most $C R D^{j-2}$. This follows by dilation from the
smooth symbol on one annulus and periodization. In particular
$\|u\|_\infty+\|\nabla u\|_\infty\le C R$. The heat semigroup
on the extended torus gives $\|\nabla\theta\|_\infty\le C R$.
Indeed on $0<t\le h$ from any starting time the supremum $M_h$
of $\sqrt t\,\|\nabla\theta(t)\|_\infty$ satisfies
\[
 M_h\le C+C R h+C R\sqrt h\, M_h
\]
by the gradient kernel estimate and the source
$w-u\cdot\nabla\theta$. Use $h=c_0 R^{-2}$ for small $c_0$.
Summing the order two multipliers up to $D=R$ costs $C R\ell_R$.
On larger annuli put one derivative on $\theta$, at cost
$C R^2/D$ per annulus. Taylor's theorem and the boundary conditions
complete \eqref{eq:taylor}.

Integrating the mean flux up to $z=2/N$, using $\ov w=0$ and
$|c-1/2|\le1/2$, gives
\[
 N\le N/2+C F/N+C R\ell_R/N^2.
\]
Thus $s\ge c_1 N$ in our regime. Use new time $t'=s^2t$,
distance $y=sz$, and keep the horizontal variables fixed. Write
\[
 n=N/s,\quad C_T=c,\quad
 V=u_h(0)/s^2,\qquad p=w_z(0)/s^2=-\nabla_h\cdot V .
\]
Suppress the prime on the new time. By the gradient structure of
$V$ in the horizontal variables and \eqref{eq:bud},
\begin{equation}
 \EE |\nabla_h V|^2=\EE p^2=1,\qquad \EE C_{T,y}(0)=n,\qquad
 \EE\int_0^{s/2}\big(C_{T,y}^2+s^{-2}|\nabla_h C_T|^2\big)\,dy=n/2 .
 \label{eq:scaled}
\end{equation}
Use the Frobenius norm of matrices. The average over the two plates
in the last formula counts each point of the layer once with weight
$1/2$. We have $n\le C$ and $R\ell_R/s^3=o(1)$.

\section{Two heat profiles on a half-line}\label{sec:cell}
For $y>0$ let $H(a,y)=\operatorname{erf}(y/(2\sqrt a))$ when
$a>0$ and $H(0,y)=1$. Define $U$ for $a\ge0$ and $Z$ for $0\le a\le1$ by
\begin{equation}
 U(a,y)=\sum_{j=0}^{\infty}(-1)^j H(a+j,y),\qquad
 Z(a,y)=U(a,y)+U(1-a,y)-1\quad (0\le a\le1).
 \label{eq:profiles}
\end{equation}
The alternating sum converges and $0\le U\le1$. Since
$U(a,y)+U(a+1,y)=H(a,y)$, we have
$Z(0,y)=Z(1,y)=0$. For $0<a<1$ the two profiles $U(a,y)$
and $U(1-a,y)$ satisfy the forward and backward heat equations,
respectively, with zero data at $y=0$. Consequently
\begin{equation}
 Z(a,0)=-1,\qquad Z_a+Z_{yy}=2 U_{yy}.
 \label{eq:zad}
\end{equation}

\begin{lemma}\label{lem:profile}
The relevant boundary flux and energy are
\begin{equation}
 \int_0^1 U_y(a,0)\,da=r_*,\qquad
 \int_0^1\int_0^\infty U_y(a,y)^2\,dy\,da=r_*/2 .
 \label{eq:cellenergy}
\end{equation}
For every fixed positive integer $D$, uniformly in $0<a<1$,
\[
 |Z|+|yZ_y|+a(1-a)|Z_a|\le C_D(1+y)^{-D}.
\]
Both $U-1/2$ and its first two $y$ derivatives decay to zero faster
than any fixed inverse power for $y\ge1$, uniformly in $0<a<1$.
\end{lemma}
\begin{proof}
On bounded ranges of $y$, the tail starting with $j=1$ and its
derivatives converge locally uniformly, including $a=0,1$.
For instance, pair consecutive terms and use the $a$ derivative
of the heat profile to get $O((1+j)^{-3/2})$ on these ranges.
The term with $j=0$ has exactly the indicated corner bounds by
the Gaussian derivative formula. Termwise integration of
$U_y(a,0)$, pairing consecutive terms, gives the sum in
the definition of $r_*$. Its terms decay as $O((1+j)^{-3/2})$.

For the uniform decay, let $\delta H(a)=H(a+1)-H(a)$.
The identity $2U+\delta U=H$ gives
\[
 U=\frac12\sum_{i=0}^{m-1}(-\delta/2)^i H
                +(-\delta/2)^m U .
\]
For $a\in[0,1]$ and $y\ge1$ the finite sum differs from $1/2$
by an exponentially small term in $y^2$ at fixed $m$. The same
estimate holds after up to two $y$ derivatives of this difference.
For $m\ge2$, $0\le j\le2$, write the $m$th differences of the
terms of $U$ as integrals of $m$th derivatives over unit cubes.
The absolute sum after $j$ derivatives in $y$ is bounded by
\[
 C_m\int_0^\infty|\partial_y^j\partial_t^m H(t,y)|\,dt
                  \le C_m' y^{2-2m-j}.
\]
In the first inequality one can integrate in one cube variable
and sum its translates before the remaining integrations.
The second follows by $t=y^2 v$, since the differentiated
Gaussian profile is integrable at both ends after this change.
The heat equation also treats the time derivative. This proves
the asserted decay by taking $m$ large.

Finally integrate $U_a=U_{yy}$, first alone and then multiplied
by $U$. Write $g(y)=U(0,y)$, so $U(1,y)=1-g(y)$. We obtain
\[
 r_*=\int_0^\infty (2g-1)\,dy,\qquad
 \int_0^1\int_0^\infty U_y^2\,dy\,da
       =\frac12\int_0^\infty (g^2-(1-g)^2)\,dy.
\]
One can first avoid the time endpoints and truncate at a finite
height, then use boundedness on compact ranges and the decay just
proved. This gives \eqref{eq:cellenergy}.
\end{proof}

\paragraph{The choice of the endpoint data.}
For a solution $C$ of the one-dimensional forward heat equation
with zero value at $y=0$, integration against $Z$ on this time
interval gives $\int C_y(a,0)\,da=2\iint C_y U_y$ when the upper
boundary terms vanish. No temperature at the initial or final time
enters the formula, because the test itself has zero endpoint values.
It therefore applies on individual time segments. In the actual layer
we will integrate in all the variables and bound the terms from the
difference between the true evolution and this one-dimensional
motion.

\section{Time segments on the plates}\label{sec:paths}
All time variables here use the units in \eqref{eq:scaled}. Set
\[
 b=(1+|\nabla_h V|^2)^{1/2},\qquad
 1\le b,\qquad \EE b\le\sqrt2 .
\]
Fix a number $M\ge1$. On a wall trajectory $X'(v)=V(X(v),v)$
write
\[
 J(v;t)=\exp\left(-\int_t^v p(X(q),q)\,dq\right).
\]
This is the horizontal Jacobian of the trajectory map from time $t$
to time $v$. The integral of $b$ will determine the endpoints.
This keeps both the derivative of the trajectory map and its inverse
bounded on a segment, for each fixed $M$.

\paragraph{Segments from a starting point.}
From the point sampled by $\EE$ at time zero use $X(0)=x$ and
stop at time $T_M$ when $\int_0^{T_M} b(X(v),v)\,dv=M$. The clock is continuous with derivative at least one. Thus $0<T_M\le M$ uniquely, and its inverse is continuous. Since $|p|\le Cb$, both $J$ and $1/J$ on each such segment are bounded by $e^{CM}$, which permits dominated convergence in the end phase at fixed $M$.
Set
\begin{equation}
     L_0=\int_0^{T_M} J(v;0)^2\,dv,\qquad
     \CC_M=M^{-1}\EE[b(x,0)\sqrt{L_0}] .
 \label{eq:cost}
\end{equation}
The coefficient $\CC_M$ retains the order of expansion and contraction.
The central comparison will be
\begin{equation}
          n\le r_*\CC_M+o_M(1)
       \qquad (R\to\infty,\ M\text{ fixed}).
 \label{eq:area}
\end{equation}

\paragraph{Segments through a sampled point.}
Introduce an independent uniform phase $\alpha\in[0,M]$ and
write $\EE_\alpha$ for expectation including this phase.
At $(t,x,\alpha)$ set $X(t)=x$ and choose $t_-,t_+$ by
\[
 \int_{t_-}^t b(X(v),v)\,dv=\alpha,\qquad
 \int_t^{t_+} b(X(v),v)\,dv=M-\alpha .
\]
Define
\[
 L_-=\int_{t_-}^t J(v;t)^2\,dv,\qquad
 L_+=\int_t^{t_+} J(v;t)^2\,dv,\qquad
 L=L_-+L_+,\qquad a=L_-/L.
\]
Put $\DD_0=\partial_t+V\cdot\nabla_h+b\partial_\alpha$.
The endpoints are constant along this operator in the phase interior.
Differentiating the reference time in the Jacobian gives
\begin{equation}
 \DD_0 L=2pL,\qquad \DD_0 a=1/L,\qquad
     (\DD_0+p y\partial_y)(y/\sqrt L)=0 .
 \label{eq:segment}
\end{equation}

\begin{lemma}[Counting a segment]\label{lem:count}
For a stationary integrable observable $\Phi$ of the sampled
space-time point and phase, or any nonnegative such observable,
\begin{equation}
 \EE_\alpha\Phi
 =\frac1M\EE\left[b(x,0)\int_0^{T_M}
       \Phi(X(v),v,\alpha(v)) J(v;0)\,dv\right],
 \qquad \alpha(v)=\int_0^v b(X(q),q)\,dq .
 \label{eq:count}
\end{equation}
This includes observables depending on both endpoints.
Consequently, for integrable $D$ on $[0,1]$,
\begin{equation}
       \EE_\alpha\big[L^{-1/2}D(a)\big]
          =\CC_M\int_0^1 D(t)\,dt .
 \label{eq:convert}
\end{equation}
\end{lemma}
\begin{proof}
In the right side of \eqref{eq:count} integrate over $0\le v\le M$
with the condition $\alpha(v)\le M$. For fixed $v$ change horizontal
variables to $X(v)$, absorbing $J(v;0)$, and shift the time origin
to the endpoint of this part of the path by stationarity. The
factor $b(x,0)$ becomes the value of $b$ a time $v$ backwards
from the new point. This is the derivative with respect to $v$ of
the accumulated phase from that past point to the new point.
Changing from $v$ to the phase proves the identity.
For \eqref{eq:convert}, on the segment starting at zero we have
$L=L_0/J(v;0)^2$ at the sampled point and $da=J(v;0)^2\,dv/L_0$.
Substitute and integrate in $a$.
\end{proof}

We will also need the identity
\begin{equation}
       \EE[b(x,0)J(T_M;0)]=\EE b .
 \label{eq:end}
\end{equation}
To see it, repeat the change of variables in \eqref{eq:count}
with $\Phi=b(X(v),v)D(\alpha(v))$. Changing to $\alpha$ on
each path gives \eqref{eq:end} at almost every end phase between
zero and $M$. Continuity and boundedness at fixed $R,M$ extend it
to $M$. Here $T_M$ is a variable time, so ordinary fixed-time
change of variables at $T_M$ alone would not justify the formula.

\subsection{Bounding the area functional}
For a positive differentiable function $j$ decaying to zero at both
ends of the real line and with the displayed integrals finite, let
\[
 H=\int_{\RR} j,\qquad K=\int_{\RR}(j')^2/j,\qquad
 g(v)=H^{-1}\int_{-\infty}^v j .
\]
By integration by parts and Cauchy--Schwarz,
\[
 \int j^2=-H\int j'(g-1/2)
 \le H K^{1/2}\left(\int j(g-1/2)^2\right)^{1/2}
 = (K H^3/12)^{1/2}.
\]
This works also for continuous piecewise smooth functions with
the indicated bounds. The constant is attained by a positive
multiple of a squared hyperbolic secant, with arbitrary translation
and positive dilation of its argument.

Take $j=J(\cdot;0)$ on $[0,T_M]$ and extend it by exponentials
of decay rate one from its two endpoints. In $H$ and $K$ the
extensions cost $1+J(T_M;0)$ each. On the original segment,
$(j')^2/j=p^2 j$. Equations \eqref{eq:count}, \eqref{eq:end}
and \eqref{eq:scaled} now give
\[
 M^{-1}\EE[b(x,0) H]=M^{-1}\EE[b(x,0) K]=1+2\EE b/M .
\]
Since $\sqrt{L_0}\le 12^{-1/4}K^{1/4}H^{3/4}$, H\"older's
inequality yields the uniform bound
\begin{equation}
           \CC_M\le 12^{-1/4}(1+2\sqrt2/M).
 \label{eq:areaGN}
\end{equation}

\subsection{Horizontal derivatives of the test parameters}
The time length of each segment is at most $M$ and
$\int_{t_-}^{t_+}|\nabla_h V|\,dv\le M$. Since
$|p|\le\sqrt2|\nabla_h V|$, the Jacobians and their inverses are
bounded by $C_M$, and $L\le C_M$. The same exponential estimate
holds for $\|D_x X\|$ by the variational equation.
Here and in integrals along a path the functions are evaluated on
that path.

Put $B_R=R\ell_R/s^2$. By \eqref{eq:taylor},
\[
 \|\nabla_h b\|_\infty+\|\nabla_h p\|_\infty\le C B_R .
\]
For either endpoint the two formulas determining the phase yield
\[
 |\nabla_h t_\pm|\le C_M B_R |t_\pm-t|
\]
by using $b\ge1$ there. In the interior of the segment,
with $v$ fixed for the differentiation,
$|\nabla_h\log J(v;t)|\le C_M B_R$.
Differentiate the two integrals $L_-,L_+$, using their comparability
to the corresponding time lengths. For $0<\alpha<M$ this gives
\begin{equation}
 |\nabla_h\log L_\pm|+|\nabla_h\log L|\le C_M B_R,\qquad
 |\nabla_h a|\le C_M B_R a(1-a) .
 \label{eq:grad}
\end{equation}
The factor $a(1-a)$ follows by differentiating the ratio $L_-/L$.
These relative bounds avoid a loss on very short segments or
near either end of a segment.

\section{Testing the true temperature equation}\label{sec:comparison}
In the scaled coordinates of \eqref{eq:scaled} write
\[
 \DD=\DD_0+p y\partial_y,\qquad
 \DD C_T-C_{T,yy}=s^{-2}\Delta_h C_T+G .
\]
The function $C_T$ is independent of the phase. By \eqref{eq:taylor},
for $0<y<s/2$ the drift discrepancy satisfies
\begin{equation}
 |G|\le C\frac{R\ell_R}{s^3} y^2
                   \left(s^{-1}|\nabla_h C_T|+|C_{T,y}|\right).
 \label{eq:error}
\end{equation}
Use the profiles of Section~\ref{sec:cell} with
\[
        U_0=U(a,y/\sqrt L),\quad U_1=U(1-a,y/\sqrt L),\quad
        Z_0=U_0+U_1-1 .
\]
Then $\DD Z_0+\partial_y^2 Z_0=2\partial_y^2 U_0$
by \eqref{eq:segment}. The decay and \eqref{eq:grad} give, for
any fixed $D\ge1$,
\begin{equation}
      |Z_0|+ B_R^{-1}|\nabla_h Z_0|\le C_{M,D}(1+y)^{-D}.
 \label{eq:zdecay}
\end{equation}
We have used $L\le C_M$. The $y$ derivatives of orders one and
two also decay uniformly for $y\ge1$ by increasing the power in
Lemma~\ref{lem:profile} to absorb factors of $1/\sqrt L$.

Take a smooth cutoff $\chi(y)$ equal to one up to $s/4$ and
vanishing beyond $s/3$, with $0\le\chi\le1$ and derivatives
of order $j$ bounded by $C_j s^{-j}$. Test the last temperature
equation with $\chi Z_0$ and take $\EE_\alpha$, integrating also
in $y$. The vector field in $\DD$ is divergence free in the
extended variables, since $\nabla_h\cdot V=-p$ and $b$ is independent
of $\alpha$. The phase boundary term vanishes because $Z$ is zero
at its time endpoints at positive heights. The plate diffusion term
is $-n$, since $Z_0|_{y=0}=-1$ in the phase interior and
$C_T|_{y=0}=0$. By integration by parts we obtain
\begin{equation}
 n=2\EE_\alpha\int_0^{s/2}\chi\,C_{T,y}\,\partial_y U_0\,dy
                         +O_M(R\ell_R/s^3+s^{-2}).
 \label{eq:cross}
\end{equation}
Here are details of the errors. The contribution from
$\chi Z_0 G$ is at most $C_M (R\ell_R/s^3)\sqrt n$ by
\eqref{eq:scaled}, \eqref{eq:error} and \eqref{eq:zdecay}.
After one horizontal integration by parts the term with
$\Delta_h C_T$ costs at most $C_M B_R\sqrt n/s$.
When $\DD$ hits $\chi$ the error contains $p y\chi' Z_0$;
use $\EE|p|\le1$ and the decay. All the other terms with a
cutoff derivative contain $Z_0$ or the $y$ derivative of a
profile on the same outer interval and are $O_M(s^{-2})$.
In particular the second vertical derivative of $U_0$ from
$\DD Z_0+\partial_y^2 Z_0$ was integrated by parts once to
obtain the displayed product.

For a direct treatment of the phase endpoints one may first
integrate on $\delta<\alpha<M-\delta$. The phase boundary terms
tend to zero by bounded convergence at fixed $R,M$ on
$0<y<s/2$. At fixed $R$ the coefficients of \eqref{eq:system}
and their derivatives are bounded on the stationary law. The
product left in \eqref{eq:cross} is integrable by the next
identity, so passing to the limit in the integrated equation
does not require uniform second derivative bounds at the two
corners.

In fact \eqref{eq:convert} and \eqref{eq:cellenergy} give
\[
 \EE_\alpha\int_0^\infty|\partial_y U_0|^2\,dy
    =\CC_M\int_0^1\int_0^\infty U_y(a,v)^2\,dv\,da
    =r_*\CC_M/2 .
\]
Use $2AB\le A^2+B^2$ and \eqref{eq:scaled} in \eqref{eq:cross}.
We obtain $n\le n/2+r_*\CC_M/2+o_M(1)$, proving
\eqref{eq:area}. Now apply \eqref{eq:areaGN}, take the upper limit
in $R$ and then let $M\to\infty$. This proves Theorem~\ref{thm:thermal}.

\subsection{What a loss in this bound measures}
Define
\[
 \mathcal E_M=\EE_\alpha\int_0^\infty
   \left|\mathbf1_{(0,s/2)} C_{T,y}-\partial_y U_0\right|^2dy
       +\EE\int_0^{s/2}s^{-2}|\nabla_h C_T|^2\,dy .
\]
The first term uses zero extension of the derivative alone.
Expanding the square and removing $\chi$ from the product in
\eqref{eq:cross} by decay gives
\begin{equation}
          n+2\mathcal E_M
            =r_*\CC_M+O_M(R\ell_R/s^3+s^{-2}).
 \label{eq:deficit}
\end{equation}
In particular large strain alone is not enough to give a large
heat flux. For a ratio approaching $q_*$, the left discrepancy
must go to zero in the successive limits of large $R$ and then
large $M$, and the area inequality must approach equality too.
The estimate also works with time intervals on a stationary law
where trajectories expand and contract repeatedly within one
segment.

\paragraph{A separate inequality for the two plates.}
One can keep the area contributions of the two plates separate.
Let $\CC_{i,M}$ use one plate alone in \eqref{eq:cost}, with
the common $s$ still used in the scaling, $i=0,1$.
Denote the corresponding scaled thermal dissipation in its half
of the layer by $d_i$, so $d_0+d_1=n$.
Cauchy--Schwarz in \eqref{eq:cross} for each plate gives
\[
            n\le \sqrt{2 r_*\CC_{i,M} d_i}+o_M(1).
\]
To state the result without assuming lower bounds for the two
$\CC_{i,M}$, replace the left side by $(n-\eps_R)_+$ where
$\eps_R=o_M(1)$ is a common upper bound for the errors.
After squaring, dividing and adding the estimates, we get
\[
       n\le r_*\frac{2\CC_{0,M}\CC_{1,M}}{\CC_{0,M}+\CC_{1,M}}
                                      + 2\eps_R .
\]
For $n\le\eps_R$ this is immediate. Otherwise it follows from
$(n-\eps_R)^2/n\ge n-2\eps_R$. Thus a small area contribution
at one plate can already be decisive.

\section{An exact profile for the limiting wall equation}\label{sec:lobe}
We explain how far the thermal calculation can go on its own.
Consider one horizontal coordinate of period two, $0<y<\infty$,
and the stationary equation with no horizontal diffusion,
\[
             V C_x+y p C_y=C_{yy},\qquad p=-V',\qquad C(x,0)=0 .
\]
There is a prescribed velocity giving all of
\[
 0\le C\le1,\qquad
 \ov{p^2}=1,\qquad
 \ov{C_y-y p C}=q_*,\qquad
        \int_0^\infty \ov{C_y^2}\,dy=q_*/2 .
\]
Thus the numerical factor in \eqref{eq:qstar} cannot be reduced by
requiring just these limiting dynamics and budgets with a freely
chosen wall velocity.

On $0<x<1$ put
\[
 V=\sqrt3\,x(1-x),\quad I=\int_0^1 V\,dx=1/\sqrt{12},\quad
 a(x)=I^{-1}\int_0^x V,\qquad
 C(x,y)=U\left(a(x),\frac{V(x)y}{\sqrt I}\right).
\]
Reflect $V$ oddly and $C$ evenly across zero and extend periodically.
The derivative $p$ has mean square one, and
$(V\partial_x+yp\partial_y)(V y)=0$.
The equation follows since $V a'=V^2/I$. The joining lines have
zero normal advective velocity. The functions are bounded and the
identity holds in the weak sense across the lines, by integration
over a truncated interval in $x$ and passage to the limit.
For example $C_y$ is locally bounded there by the derivative formula
for $H$ and boundedness of $V/\sqrt a$ on the unit interval.
Horizontal averaging gives a constant flux.
By changing variables to $a$ and $V y/\sqrt I$ we get
\[
 \ov{C_y(0)}=\sqrt I\int_0^1 U_y(a,0)\,da=q_*,\qquad
 \int_0^\infty\ov{C_y^2}\,dy
       =\sqrt I\int_0^1\int_0^\infty U_y^2\,dy\,da=q_*/2 .
\]
The factor $\sqrt I$ in the last equality uses the same change of
variables at fixed $x$ followed by $da=V\,dx/I$.

The pair of profiles also respects the loss of thermal variance
at every temperature level. For any $C^2$ function $h$ on $[0,1]$,
\[
 \int_0^\infty \ov{(h''(C)+h''(1-C)) C_y^2}\,dy
                     =q_*(h'(1)-h'(0)).
\]
Indeed use $h(U)+h(1-U)$ in the heat equation. Its endpoint
difference vanishes since $U(0,y)+U(1,y)=1$. The wall derivative
and the factor $\sqrt I$ give the right side. This example has
no Stokes coupling and is not a solution of \eqref{eq:system}.

\section{Stokes response and the mean flux}\label{sec:mechanical}
We now prove Theorem~\ref{thm:stokes}. Use the original upward
coordinate and vertical velocity throughout this part.
Put $B=(R/N)^{1/3}$. The estimates $N\le C\sqrt F$ and
$F\le CR$ from Section~\ref{sec:data} give $B\ge cR^{1/6}\to\infty$.
For each nonzero horizontal wave vector $k$ use
\[
 y=Bz,\quad x=|k|/B,\quad W=B^2\widehat w_k/R,\quad
 T_k=\widehat T_k,\quad A_x=-\partial_y^2+x^2,\quad
 \xi=A_x W/x .
\]
Fourier coefficients are for the normalized horizontal integral.
Both $W$ and $\xi$ vanish at $0,B$ by the boundary conditions and
incompressibility. We have
\begin{equation}
 A_x\xi=x T_k,\quad
 D_0=W'(0),\quad D_1=-W'(B),\quad
 F^2=\frac{R^2}{2 B^2}\EE_0\sum_{k\ne0}(|D_0|^2+|D_1|^2).
 \label{eq:modes}
\end{equation}
In the sum we use the pair of traces belonging to each mode.
The sign of $D_1$ is immaterial for this formula.

Define two nonnegative functions on the half-line by
\begin{equation}
 a(y)=k_0 y e^{-2\beta y},\qquad d(y)=t_0 y e^{-\gamma y},
 \qquad
 (k_0,\beta,t_0,\gamma)=(7/4,2/3,10,29/20).
 \label{eq:weights}
\end{equation}
Use subscripts $0,1$ on the functions to mean evaluation at $y$
and $B-y$, respectively. Put
\begin{equation}
 E_x=\int_0^B \left(|\xi|^2+(a_0+a_1)|T_k|^2
                  +(d_0+d_1)\operatorname{Re}(\overline{T_k} W)\right)dy .
 \label{eq:energy}
\end{equation}
A bar on a complex coefficient means complex conjugation.
The last term can have either sign on one wave. Its integral summed
over waves is small in stationary expectation. This permits a gain
in controlling the plate traces.

\begin{lemma}\label{lem:sum}
The stationary mean satisfies
\[
      \frac12\EE_0 \sum_{k\ne0} E_x
              \le\frac12+\frac{k_0}{16\beta^2}+o(1)
              =\frac{191}{256}+o(1).
\]
\end{lemma}

\begin{proof}
Using \eqref{eq:modes} and integrating by parts gives
$\int_0^B|\xi|^2=\int_0^B\overline{T_k}W$.
After summation and averaging this contributes $1-1/N$ before
the factor $1/2$. At any height the sum of $|T_k|^2$ over
$k\ne0$ equals the horizontal variance, at most $1/4$
because $0\le T\le1$. Use $\int_0^\infty a=k_0/(4\beta^2)$.
Finally write $m(y)=\EE_0\ov T(y/B)$ for the mean in the new
coordinate. The last identity in \eqref{eq:bud} yields
\[
     \EE_0\sum_{k\ne0}\overline{T_k} W
             =\frac1B+\frac1N m'(y).
\]
Each of the two $d$ terms therefore contributes $O(B^{-1}+N^{-1})$
by integration by parts, since $0\le m\le1$ and $d$ has bounded
integral and total variation.
\end{proof}

\begin{lemma}[Two traces]\label{lem:traces}
For all sufficiently large $B$, uniformly over $x>0$,
$\xi,T_k$ as in \eqref{eq:modes} satisfy
\begin{equation}
 E_x\ge0,\qquad |D_0|^2+|D_1|^2\le(q_0+o(1))E_x,\qquad
                         q_0=17/320 .
 \label{eq:trace}
\end{equation}
Here $o(1)$ tends to zero as $B\to\infty$.
\end{lemma}

Combining these two lemmas with \eqref{eq:modes} proves
Theorem~\ref{thm:stokes}, because $R^2/B^2=R^{4/3}N^{2/3}$.
It remains to prove Lemma~\ref{lem:traces}.

\subsection{Hilbert space estimate}
In this section $\|\cdot\|$ denotes the $L^2$ norm, the corresponding
direct sum norm or the induced operator norm. Write $A_{x,B}^{-1}$
for the Dirichlet inverse on the finite interval.
Use the maps
\begin{equation}
 v=(\sqrt{a_i}\,T_k)_{i=0,1},\quad
 K_B=(K_{i,B})_{i=0,1},\qquad
 K_{i,B}=\frac{d_i}{2\sqrt{a_i}}\,x A_{x,B}^{-1}.
 \label{eq:stack}
\end{equation}
In particular the two copies share the same input. We have
\[
 E_x=\|\xi\|^2+\|v\|^2+2\operatorname{Re}(v,K_B\xi).
\]
We use scalar products linear in the second argument.

For any such map $K$ with $\|K\|<1$ and corresponding energy $E$,
we have $E\ge (1-\|K\|)(\|\xi\|^2+\|v\|^2)$ and
\begin{equation}
 |(h,\xi)+(g,v)|^2
 \ \le\ E\left(\|h\|^2+\|l\|^2+
               \frac{\|K^*l\|^2}{1-\|K\|^2}\right),\qquad l=g-Kh .
 \label{eq:dual}
\end{equation}
Indeed the energy is the sum of $\|\xi+K^*v\|^2$ and
$(v,(I-KK^*)v)$. Cauchy--Schwarz gives the bound with
$(l,(I-KK^*)^{-1}l)$ in place of the last two terms. Use
the geometric series and $\|(K^*K)^j\|\le\|K\|^{2j}$
to obtain \eqref{eq:dual}.

Let $A_x^{-1}$ act on the half-line with zero value at $0$, and put
\[
 K=\frac{d}{2\sqrt a}\,x A_x^{-1},\qquad
 r=2(\gamma-\beta)=47/30 .
\]
For clarity, the kernels of $A_x^{-1}$ and $A_{x,B}^{-1}$ are
denoted by $G,G_B$, respectively, at the current $x$. We have
\begin{align}
 x G(y,v)&=\tfrac12(e^{-x|y-v|}-e^{-x(y+v)}), \nonumber\\
 0\le x(G-G_B)(y,v)&\le\tfrac12 e^{-x(B-y)}e^{-x(B-v)}
                                   \qquad(0\le y,v\le B).
 \label{eq:green}
\end{align}
The boundary correction has the exact form
\[
   (G-G_B)(y,v)=G(B,v)\sinh(xy)/\sinh(xB).
\]
Since $\int_0^\infty (xG(y,v))^2\,dv=
 [1-(1+2xy)e^{-2xy}]/(4x)$, the squared Hilbert--Schmidt norm of
$K$ is
\begin{equation}
 \kappa(x)=\frac{t_0^2 x(3r+2x)}{4 k_0 r^2(2x+r)^3}<0.99 .
 \label{eq:kappa}
\end{equation}
For comparison with the independent integral calculation, putting $v=r+2x$ gives $v^3-r^2v-4xr^2=4x^2(3r+2x)$. Thus
\[
\frac{t_0^2}{16k_0x}\left(\frac{1}{r^2}-\frac{1}{v^2}-\frac{4x}{v^3}\right)=\kappa(x).
\]
The formula follows by integrating with $d^2/(4a)$, with the rational
inequality verified in Section~\ref{sec:cert}. In particular
$\kappa(x)\to0$ as $x\to0$ or $x\to\infty$.
The squared norm of each $K_{i,B}$ is at most $\kappa(x)$
by kernel domination and reflection.

\paragraph{Small horizontal frequencies.}
We always have $\|K_B\|^2\le 2\kappa(x)$.
The left trace is $(xP_B,\xi)$ where
$P_B(y)=\sinh(x(B-y))/\sinh(xB)\le e^{-xy}$, and the right
trace uses the reflection of this kernel. Thus the sum of squares
is at most $x\|\xi\|^2$. Fix $\delta>0$ small enough that
$2\kappa(x)\le 1/4$ and $2x\le q_0$ for $0<x<\delta$.
The energy estimate preceding \eqref{eq:dual} proves the result
on this range, even if $xB$ is small.

\paragraph{Separation of the two plates for $x\ge\delta$.}
We give the uniform estimates that allow passage to a half-line.
For any $D>0$, the squared integral of the kernel of $K$ over
$\{y>D\}\cup\{v>D\}$ is at most $C_\delta e^{-c_\delta D}$.
In fact, on $y>D/2$ integrate the square of $xG$ first in $v$
and use $d^2/a=(t_0^2/k_0)y e^{-r y}$. On $y\le D/2$, $v>D$
use $xG\le e^{-\delta(v-y)}/2$.
The same bound holds for $K_{0,B}$, extended by zero outside
$[0,B]^2$. On $[0,B/2]^2$ their difference tends to zero in
Hilbert--Schmidt norm by \eqref{eq:green}, uniformly in $x\ge\delta$.
Consequently $K_{0,B}$ is within $o(1)$ of $K$ in operator norm
after zero extension. The reflected statement holds for $K_{1,B}$
in right plate coordinates.

In particular $\|K_{0,B}K_{1,B}^*\|=o(1)$, as seen by truncating
both kernels to the squares of side $B/3$ near their own plates.
The two diagonal blocks of $K_B K_B^*$ have norms at most
$\kappa(x)$. We obtain
\begin{equation}
 \|K_B\|^2\le\kappa(x)+o(1)
                         \qquad (x\ge\delta).
 \label{eq:KB}
\end{equation}
This also proves positivity of $E_x$ for all sufficiently large
$B$. The error in replacing $(1-\|K_B\|^2)^{-1}$ by its upper
bound $(1-\kappa(x))^{-1}+o(1)$ is uniform by \eqref{eq:kappa}.

\subsection{Representatives of the traces}\label{sec:reps}
On the half-line the trace uses the function $x e^{-xy}$.
Take $u$ of the form \eqref{eq:trial} below, so $u/\sqrt a\in L^2$.
For $\xi$ in the Dirichlet domain with $A_x\xi=xT_k$, we can use
\begin{equation}
 h=x e^{-xy}-A_xu,\qquad g=x u/\sqrt a
 \label{eq:rep}
\end{equation}
as a representative in \eqref{eq:dual}. This follows by
integration by parts. We will use such integration by parts only on
a finite interval, with a cutoff. Define
\begin{align}
 \Gamma&=(1+d/2)u-\tfrac14 d\,y e^{-xy},&
 l=g-Kh&=\frac{x}{\sqrt a}\Gamma,\nonumber\\
 K^*l&=\frac{t_0 x^2}{2 k_0} A_x^{-1}
              \big(e^{-(\gamma-2\beta)y}\Gamma\big) . &&
 \label{eq:ell}
\end{align}
Indeed $A_x^{-1}e^{-xy}=y e^{-xy}/(2x)$.
Section~\ref{sec:cert} proves the following assertion.

\begin{lemma}[Half-line inequality]\label{lem:half}
For every $x>0$ there exists a real function of the form
\begin{equation}
 u(y)=e^{-(x+\lambda)y}\sum_{j=1}^5 z_j y^j,\qquad \lambda=29/15 ,
 \label{eq:trial}
\end{equation}
such that
\begin{equation}
       \|h\|^2+\|l\|^2+\frac{\|K^*l\|^2}{1-\kappa(x)}
                                           \le q_0 .
 \label{eq:half}
\end{equation}
The coefficients $z_j$ can be taken as rational functions of $x$
without poles on $x>0$.
\end{lemma}

We now give the finite interval argument conditional only on this
lemma. In the rest of Section~\ref{sec:mechanical}, a uniform error
means uniform for all $x\ge\delta$ with $\delta$ fixed as above.
The coefficients of $u$ in the lemma have at most polynomial
growth at infinity. Hence for $y\ge1$ the functions $u,u',u''$,
$x^2u$, $h$, $g$ and $l$ decay exponentially in $y$ uniformly.
For $g,l$ we used $\lambda>\beta$ and $\gamma>\beta$.
Every power of $x$ is absorbed by a fixed fraction of $e^{-xy}$
when $x\ge\delta$ and $y\ge1$. Moreover $\|h\|,\|l\|,\|K^*l\|$
are uniformly bounded by \eqref{eq:half}, and so is
$\|g\|\le\|l\|+\|Kh\|$.

Choose $u_B$ from \eqref{eq:trial} by multiplying by a smooth
cutoff in $y/B$, equal to one up to $y=B/4$ and zero from
$y=B/3$ onwards. Define
\begin{equation}
 h_0=xP_B-A_xu_B,\qquad
 g_0=(x u_B/\sqrt{a_0},0),\qquad l_0=g_0-K_Bh_0 .
 \label{eq:repleft}
\end{equation}
For clarity, with $\chi_B(y)=\chi(y/B)$ the commutator is
\[
 [A_x,\chi_B]u=-2B^{-1}\chi'(y/B)u'-B^{-2}\chi''(y/B)u .
\]
It has norm at most $C_\delta(B^{-1}+B^{-2}) e^{-c_\delta B}$ for $B\ge4$ by the preceding uniform bounds on $y\ge B/4$. The discarded tails of $A_xu$ and $xu/\sqrt a$ are $O_\delta(e^{-c_\delta B})$, with smaller $c_\delta>0$ if necessary.
These give $D_0=(h_0,\xi)+(g_0,v)$ exactly, since the cutoff
test is Dirichlet. After zero extension, $h_0$ and the first
component of $g_0$ are within $o(1)$ in norm of $h,g$.
In addition to the preceding tail estimates, use
\[
    0\le e^{-xy}-P_B(y)= e^{-xB}\frac{\sinh(xy)}{\sinh(xB)}
       \le e^{-xB} e^{-x(B-y)} .
\]
The $L^2$ norm of $x$ times the last expression on $[0,B]$
is at most $\sqrt{x/2}\,e^{-xB}$, uniformly small.

By the kernel localization used for \eqref{eq:KB},
$K_{1,B}h_0=o(1)$ in norm. Therefore $l_0$ is within $o(1)$ of
$(l,0)$, and $K_B^*l_0$ is within $o(1)$ of $K^*l$.
Here and below the comparison on a half-line uses zero extension.
Also $K^*l$ has uniformly small tails, by the kernel estimate
with $v>D$ and boundedness of $\|l\|$. In detail, $\|{\bf1}_{v>D}K^*l\|_2^2\le\|l\|_2^2\int_{v>D}\int_0^\infty |K(y,v)|^2\,dy\,dv\le C_\delta e^{-c_\delta D}$.
All statements hold for $D_1$ upon reversing $y$ and switching
the two components, giving $h_1,g_1,l_1$ for the right plate.

For any complex numbers $\alpha_0,\alpha_1$ with
$|\alpha_0|^2+|\alpha_1|^2=1$, use the representatives
$\sum_i\alpha_i h_i$ and $\sum_i\alpha_i g_i$ in \eqref{eq:dual}.
The squared norms of the combinations of $h_i,l_i,K_B^*l_i$
equal respectively $\|h\|^2,\|l\|^2,\|K^*l\|^2$ up to $o(1)$.
Indeed truncating to the respective halves of the interval makes
the cross products zero and costs $o(1)$ in norm.
By \eqref{eq:KB} and \eqref{eq:half} this proves
\[
 \left|\sum_{i=0}^1\overline{\alpha_i}D_i\right|^2
                      \le (q_0+o(1))E_x.
\]
The supremum over $\alpha$ proves Lemma~\ref{lem:traces}
without a factor of two from summing separate bounds.

\section{An exact sign certificate}\label{sec:cert}
Here we prove Lemma~\ref{lem:half} by finite polynomial tests.
All the rational calculations are implemented in
\texttt{verify.py} using only the Python standard library.
We specify the tests so they can also be reproduced independently.

\subsection{Quadratic form}
Multiply the term $x e^{-xy}$ in $h$ and the term
$-d y e^{-xy}/4$ in $\Gamma$ by an extra real parameter $z_0$.
Define the real symmetric matrix $M$ in the variables
$z=(z_0,\ldots,z_5)$ by
\begin{equation}
 z^\top M z=
   \|h\|^2+\|l\|^2+\frac{\|K^*l\|^2}{1-\kappa(x)}-q_0 z_0^2
 \label{eq:form}
\end{equation}
with these replacements and \eqref{eq:trial}.
The last five rows and columns give a positive definite principal
submatrix. Indeed the term $\|A_xu\|^2$ alone is positive for
nonzero $u$ in the trial space. It follows that if $\det M<0$
then the minimum at $z_0=1$ is negative by the Schur complement. Writing $C$ for this positive block and $b$ for the off-diagonal column, the minimizing vector is $-C^{-1}b$ and the minimum is $M_{00}-b^TC^{-1}b=\det M/\det C$. This is a pointwise argument for each $x>0$.
The minimizing coefficients are rational with no pole on $x>0$,
since the entries are rational there and that principal submatrix
is nonsingular. This proves the lemma once we verify the signs.

\paragraph{Entries.}
Use the basis $Y_{a,i}=y^i e^{-(x+a)y}$. For $1\le j\le5$,
the coefficients of $z_j$ in $h,\Gamma$ are, respectively,
\begin{align*}
 &(\lambda^2+2x\lambda)Y_{\lambda,j}
       -2j(x+\lambda)Y_{\lambda,j-1}
       +j(j-1)Y_{\lambda,j-2},\\
 &Y_{\lambda,j}+(t_0/2)Y_{\lambda+\gamma,j+1}.
\end{align*}
Omit the zero term at $j=1$. The coefficients of $z_0$ are
$xY_{0,0}$ and $-(t_0/4)Y_{\gamma,2}$.
For the first two norms in \eqref{eq:form}, the products of
basis functions for $h$ and $\Gamma$ are thus integrated with
the respective factors
\[
  \frac{(i+j)!}{(2x+a+b)^{i+j+1}},\qquad
  \frac{x^2}{k_0}\frac{(i+j-1)!}{(2x+a+b-2\beta)^{i+j}}
\]
for basis indices $(a,i),(b,j)$. The first diagonal term from $h$
is simply $x/2$.

For the third norm one needs the Gram matrix of the Dirichlet
inverse acting on exponential polynomials. For $p,q>0$,
\[
 (A_x^{-1}e^{-py},A_x^{-1}e^{-qy})
   =\frac{(x+p)^{-1}+(x+q)^{-1}}
              {2x(x+p)(x+q)(p+q)} .
\]
This follows by integrating the product using
$A_x^{-1}e^{-py}=(e^{-py}-e^{-xy})/(x^2-p^2)$ with removable
values taken by continuity. Differentiate using
$(-\partial_p)^i(-\partial_q)^j$ at fixed $x$. The result is
\begin{align}
 &\frac{i!j!}{2x}\sum_{\ell=0}^i\sum_{m=0}^j
 \binom{i+j-\ell-m}{i-\ell}
       \frac{1}{(p+q)^{i+j-\ell-m+1}} \nonumber\\[-3pt]
 &\hspace{15mm}\cdot
 \left(\frac{\ell+1}{(x+p)^{\ell+2}(x+q)^{m+1}}
       +\frac{m+1}{(x+p)^{\ell+1}(x+q)^{m+2}}\right).
 \label{eq:gram}
\end{align}
Use this with $p=x+a+\gamma-2\beta$, $q=x+b+\gamma-2\beta$
for the two basis functions in $\Gamma$, and multiply by
$(t_0x^2/(2k_0))^2/(1-\kappa(x))$. This gives precisely the
last norm contribution by \eqref{eq:ell}.

\subsection{Polynomial sign checks}
Set $X=120x$ and define the polynomials in $X$
\[
 Q_d=4k_0 r^2(2x+r)^3,\qquad
 Q=Q_d-t_0^2 x(3r+2x).
\]
The first sign check is $P_1=Q-Q_d/100>0$, proving
\eqref{eq:kappa}. Clear the denominators in $M$ by
\begin{equation}
 D(X)=Q(X)\prod_{(a,j)\in\mathcal S}(X+a)^j,
 \label{eq:den}
\end{equation}
where the list $\mathcal S$ is
\begin{align*}
 &(94,7),\ (116,6),\ (123,13),\ (152,10),\ (188,5),\\
 &(210,15),\ (217,8),\ (232,11),\ (239,11),\ (246,11),\\
 &(304,9),\ (326,12),\ (333,12),\ (420,13).
\end{align*}
These exponents are the largest denominator multiplicities
among the summands, adding multiplicities of identical factors
within each summand. This is one common positive multiplier for
every entry. A further common positive rational constant can be
used to make the coefficients integers.

The second sign check is $P_2=-\det(D M)>0$.
The largest degree among the entries of $D M$ is 147.
Here is the full sign test for a polynomial $P$ of degree $n$.
Check that the coefficients of $P(256+t)$ are nonnegative and
the constant term is positive. For each remaining interval
$[a,b]$, check that the coefficients of
\[
 (1+t)^n P\left(a+\frac{(b-a)t}{1+t}\right)
\]
are nonnegative with positive first and last coefficients.
One can also use the stronger sufficient test of nonnegative
coefficients with positive constant for $P(a+t)$.
The following calculations succeed with no subdivision beyond
the indicated intervals.
\[
 \begin{array}{c|r|l|l}
      & n & [a,b]\text{ tested} & \text{tail}\\ \hline
 P_1&3&[0,32],\ [32,64],\ [64,128],\ [128,256]&[256,\infty)\\
 P_2&861&[0,256]&[256,\infty)
 \end{array}
\]
These tests certify strict positivity and prove Lemma~\ref{lem:half}.
In the program the transformed coefficients can be computed in
reverse order by starting from the coefficients $c_i$ of $P(a+t)$
and expanding $\sum_{i=0}^n c_i(b-a)^i(1+t)^{n-i}$.
The determinant uses Laplace expansion along the last row, keeping
each minor with the first $j$ rows and a set of $j$ columns once.

\subsection{Numerical enclosures for the heat profile}
For the $j$th summand $S_j$ of $r_*$ without the
prefactor, $j\ge1$, the second difference of $\sqrt v$ gives
\[
 \frac1{4(2j+2)^{3/2}}\le S_j\le\frac1{4(2j)^{3/2}}.
\]
Indeed the second derivative with reversed sign is integrated
with a triangular weight of mass one. After summing and comparing
with integrals the remainder from $j=m$ onwards lies between
$1/(4\sqrt{2(m+1)})$ and $1/(4\sqrt{2(m-1)})$. The script uses
$m=50000$ and bounds each square root by adjacent multiples of
$10^{-18}$ via integer square roots. It encloses $\pi$ by the
alternating series for $16\arctan(1/5)-4\arctan(1/239)$.
Checking powers with rational arithmetic yields
\begin{align*}
 0.8578046&<r_*<0.8578048,\qquad
 0.4608855<q_*<0.4608856,\\
 0.1498785&<\left(\sqrt{q_0\cdot191/256}\ q_*^2\right)^{3/5}
                                           <0.1498786 .
\end{align*}
These are enclosures of the constants in the bounds. They do not
give lower bounds on the flux in the original equations.
\section*{Reproducibility}
The \href{https://github.com/Wangzhonghan311/stress-free-convection/tree/v1.0.0/checks}{accompanying Python programs} check finite identities, polynomial inequalities and numerical bounds. An independent fraction-free calculation compares the polynomial determinant at 883 distinct arguments, exceeding its degree bound of 882. The compactness and geometric arguments are analytic. The programs do not verify the continuum theorems.
\section*{Author contributions and AI use}
Zhonghan Wang directed the research, selected the questions and made the decisions at each stage. He reviewed and understood the proofs and takes responsibility for this work. OpenAI Codex assisted with literature searches, derivations, drafting, programming and computational checks. Google Gemini was used to review the mathematical arguments.

\end{document}